\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,textwidth=153mm,textheight=239mm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,tikz}
\usepackage{needspace}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[colorlinks,allcolors=blue!40!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Pseudoforest bisections of graphs of maximum degree five},pdfauthor={Amir Jafari}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{setting}[theorem]{Setting}
\numberwithin{equation}{section}
\newcommand{\TT}{\mathcal T}
\newcommand{\KK}{\mathcal K}
\newcommand{\IIp}{\mathcal I_+}
\newcommand{\IIm}{\mathcal I_-}
\newcommand{\Vp}{V_{+}}
\newcommand{\Vm}{V_{-}}
\newcommand{\bd}{\partial}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\definecolor{cred}{RGB}{170,30,30}
\definecolor{cblue}{RGB}{25,80,165}
\tikzset{
  pt/.style={circle,fill=black,inner sep=1.8pt},
  rv/.style={circle,draw=cred,fill=cred,inner sep=1.9pt},
  bv/.style={rectangle,draw=cblue,fill=white,line width=.9pt,inner sep=2.3pt},
  re/.style={draw=cred,line width=1pt},
  be/.style={draw=cblue,line width=1pt,densely dashed},
  ce/.style={draw=black!45,line width=.5pt},
  blk/.style={draw,rounded corners=3pt,align=center,inner sep=6pt,minimum width=30mm,minimum height=12mm,font=\small},
  lab/.style={font=\small},
}
\title[Pseudoforest bisections]{Pseudoforest bisections of graphs\\of maximum degree five}
\author{Amir Jafari}
\address{New Uzbekistan University, Tashkent, Uzbekistan}
\date{}
\begin{document}

\begin{abstract}
A \emph{pseudoforest bisection} of a graph is a partition of its vertex set into two classes whose sizes differ by at most one, such that every connected component of either induced subgraph contains at most one cycle. Such bisections were studied by da Silva and Dahab in connection with Tutte's three-flow conjecture. DeVos, Ghanbari and \v S\'amal conjectured that every 4-edge-connected 5-regular graph admits a pseudoforest bisection.

We prove this conjecture in a stronger form. Every simple graph of maximum degree at most five admits a pseudoforest bisection. Among connected loopless multigraphs of maximum degree at most five, exactly six exceptions exist. Each is 5-regular, with a central vertex joined by bridges to five pieces of two possible types. We recover the pieces by minimising the largest number of monochromatic edges along a sequence of vertex flips between pseudoforest colourings of opposite majorities.

We answer a question of da Silva by constructing a simple 5-edge-connected 5-regular graph on 28 vertices whose unique maximum bisection, up to symmetry, fails the pseudoforest condition. For any fixed bisection of a graph with degrees three or five, we express the largest three-flow cut violation in terms of component excess and matching deficiency. For deficient pseudoforest bisections of connected 5-regular graphs, we give a sharp lower bound on the maximum ratio of imbalance to cut size, attained at infinitely many orders.
\end{abstract}
\maketitle

\section{Introduction}

Consider a partition of the vertices of a graph of maximum degree five that maximises the number of edges between the two classes. Each vertex has at most two incident edges within its own class, since otherwise moving it to the other class would increase the number of crossing edges. Consequently, each class induces a disjoint union of paths and cycles.

Can we obtain such a partition in which the sizes of the two classes differ by at most one? The complete bipartite graph \(K_{3,5}\) shows that we cannot. Indeed, in every bisection of \(K_{3,5}\), one of the two classes induces a \(K_{1,3}\).

Thus, to achieve balance, we must allow branching. But must we also allow more than one cycle in a connected component?

A \emph{bisection} partitions the vertices into two classes whose sizes differ by at most one. A \emph{pseudoforest} is a graph in which each component has at most one cycle, or equivalently no component has more edges than vertices. A \emph{pseudoforest bisection} is a bisection in which both classes induce pseudoforests. All graphs are finite and loopless. We count parallel edges separately, so a pair of parallel edges is a cycle.

\subsection*{The question from three-flows}
The same question arises naturally from a seemingly different direction. Tutte's three-flow conjecture asserts that every 4-edge-connected graph admits a nowhere-zero three-flow. Remarkably, in a 5-regular graph, such a flow already determines a pseudoforest bisection.

To see this, reduce the flow modulo three, so that every edge carries a value of \(+1\) or \(-1\). Reversing the direction of every edge carrying \(-1\), we obtain a flow modulo three in which every edge carries \(+1\). Consequently, the difference between the outdegree and the indegree at each vertex is divisible by three. Since every vertex has degree five, this difference must be either \(+3\) or \(-3\). Colour the positive vertices red and the negative vertices blue. Since the differences sum to zero, the two colour classes have equal size.

Now each red vertex has exactly one incoming edge. Consequently, any set of \(s\) red vertices spans at most \(s\) edges. The same argument, with outgoing edges, applies to the blue vertices. Thus both colour classes induce pseudoforests.

Can we reverse the argument? Each red component \(C\) requires exactly \(|V(C)|-|E(C)|\) incoming edges from outside, and similarly for outgoing edges of blue components. Thus the edges directed from blue to red must pair the red and blue trees perfectly. Da Silva and Dahab~\cite[Theorem~1]{SD} proved that the existence of such a pairing is also sufficient.

How restrictive is the pseudoforest condition alone? Already in 2005, da Silva and Dahab~\cite[p.~94]{SD} remarked that they knew of no 5-regular graph without a pseudoforest bisection. Under the connectivity hypothesis of Tutte's conjecture, the following conjecture was subsequently proposed.

\begin{conjecture}[DeVos, Ghanbari and \v S\'amal~\cite{KAMAK}]\label{conj:kamak}
Every 4-edge-connected 5-regular graph admits a pseudoforest bisection.
\end{conjecture}

We prove Conjecture~\ref{conj:kamak} in a stronger form. In fact, among all connected loopless multigraphs of maximum degree at most five, exactly six fail to admit a pseudoforest bisection. All six are 5-regular, and each has parallel edges and five bridges incident with a common vertex. In particular, every simple graph of maximum degree at most five admits a pseudoforest bisection.

\subsection*{The six exceptions}
The six exceptional graphs share a simple structure. Each consists of a central vertex \(v\) joined by bridges to five disjoint rooted graphs, each of one of the two types shown in Figure~\ref{fig:pieces}.
\begin{itemize}
\item \textbf{Type A.} Three vertices \(w,x,y\), with edge multiplicities \(2,2,3\) on \(wx,wy,xy\), respectively.
\item \textbf{Type B.} A copy of \(K_5\) in which two independent edges \(xy\) and \(x'y'\) are doubled. The remaining vertex is \(w\).
\end{itemize}
We call \(\{x,y\}\) and, in type B, \(\{x',y'\}\) the \emph{pairs} of the piece.

In either case the root \(w\) has degree four and all other vertices have degree five. Joining each root to \(v\) therefore gives a 5-regular graph. Denote by \(F_j\) the graph obtained using \(j\) pieces of type B and \(5-j\) pieces of type A, where \(0\le j\le5\). The graph \(F_j\) has order \(16+2j\). Figure~\ref{fig:F1} shows \(F_1\).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\node[rv,label=below:\(w\)] (w) at (0,0) {};
\node[rv,label=right:\(x\)] (x) at (1.8,.95) {};
\node[bv,label=right:\(y\)] (y) at (1.8,-.95) {};

\draw[re] (w) to[bend left=12] (x) (w) to[bend right=12] (x);
\draw[ce] (w) to[bend left=12] (y) (w) to[bend right=12] (y);
\draw[ce] (x)--(y) (x) to[bend left=20] (y) (x) to[bend right=20] (y);
\node at (.6,-1.95) {Type A};
\end{scope}
\begin{scope}[xshift=62mm]
\node[rv,label=below:\(w\)] (o) at (0,0) {};
\node[rv,label=above:\(x\)] (a) at (1.12,1.06) {};
\node[bv,label=right:\(y\)] (b) at (2.63,.67) {};
\node[rv,label=right:\(x'\)] (c) at (2.63,-.67) {};
\node[bv,label=below:\(y'\)] (d) at (1.12,-1.06) {};

\draw[re] (o)--(a)--(c)--(o);
\draw[be] (b)--(d);
\draw[ce] (o)--(b) (o)--(d) (a)--(d) (b)--(c);
\draw[ce] (a)--(b) (a) to[bend left=23] (b) (c)--(d) (c) to[bend left=23] (d);
\node at (1.0,-1.95) {Type B};
\end{scope}
\end{tikzpicture}
\caption{A piece of each type with a red majority. Red vertices are filled discs and blue vertices are open squares. Red edges are solid, blue edges dashed, and edges between the classes grey.}\label{fig:pieces}
\end{figure}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[line width=.6pt,font=\small]
\foreach \i/\ang in {1/90,2/162,3/234,4/306}{
  \begin{scope}[rotate=\ang]
   \coordinate (w\i) at (1.15,0);
   \coordinate (x\i) at (2.35,.58);
   \coordinate (y\i) at (2.35,-.58);
   \draw (0,0)--(w\i);
   \draw (w\i) to[bend left=14] (x\i) (w\i) to[bend right=14] (x\i);
   \draw (w\i) to[bend left=14] (y\i) (w\i) to[bend right=14] (y\i);
   \draw (x\i)--(y\i) (x\i) to[bend left=28] (y\i) (x\i) to[bend right=28] (y\i);
   \foreach \p in {w\i,x\i,y\i} \node[pt] at (\p) {};
  \end{scope}}
\begin{scope}[rotate=18]
   \coordinate (o) at (1.15,0);
   \coordinate (a) at (1.95,.98);
   \coordinate (b) at (3.1,.62);
   \coordinate (c) at (3.1,-.62);
   \coordinate (d) at (1.95,-.98);
   \draw (0,0)--(o);
   \draw (o)--(a)--(b)--(c)--(d)--cycle (o)--(b)--(d)--(a)--(c)--(o);
   \draw (a) to[bend left=25] (b) (c) to[bend left=25] (d);
   \foreach \p in {o,a,b,c,d} \node[pt] at (\p) {};
\end{scope}
\node[pt,label={[label distance=1pt]54:\(v\)}] at (0,0) {};
\end{tikzpicture}
\caption{The graph \(F_1\) consists of four pieces of type A and one of type B, attached to \(v\) by bridges.}\label{fig:F1}
\end{figure}

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
Up to isomorphism, \(F_0,\ldots,F_5\) are precisely the connected loopless multigraphs of maximum degree at most five that admit no pseudoforest bisection.
\end{theorem}
\Needspace{5\baselineskip}
\begin{corollary}\label{cor:general}
Every simple or bridgeless graph of maximum degree at most five admits a pseudoforest bisection.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main} to each connected component, alternating the majority colour among the components of odd order.
\end{proof}

\subsection*{Why the six exceptions fail}
Suppose that \(F_j\) admits a pseudoforest bisection. We claim that the two vertices of each pair have different colours. In a piece of type A, this follows immediately from the triple edge. In a piece of type B, the majority colour occurs at least three times. It cannot contain both ends of a doubled edge, since together with a third vertex of the same colour they would span at least four edges. Thus the majority consists of the root and one vertex from each pair.

In either type, the root lies on a monochromatic cycle (Figure~\ref{fig:pieces}). Since every pair contributes one vertex of each colour, the centre \(v\) and the five roots must split equally between the two colours. Hence exactly two roots share the colour of \(v\). But even two are too many. Their monochromatic cycles are joined through \(v\), a contradiction.

\subsection*{Sharpness}
The degree bound is best possible even for 2-connected simple graphs of even order. Subdivide one edge of \(K_7\) once. In any two-colouring, at least four of the seven original vertices receive the same colour and span at least five edges.

\subsection*{Why allow the class sizes to vary?}
Our opening argument, which recovers a special case of Lov\'asz's decomposition theorem~\cite{Lovasz}, relies on the freedom to move a single vertex. For graphs of even order, such a move destroys balance. Could we instead maximise the number of crossing edges among all bisections? In Section~\ref{sec:max} we construct a simple 5-regular graph whose unique maximum bisection, up to symmetry, exhibits the very obstruction we have just encountered --- five edges on four vertices of one class.

Could a local degree bound suffice? Iarochkin et al.~\cite[Corollary~1.2]{IMS} proved that every simple graph of maximum degree at most five admits a bisection in which each vertex \(x\) has at most \(\lceil d(x)/2\rceil\) neighbours of its own colour. This condition is neither necessary nor sufficient for a bisection to be a pseudoforest bisection. In \(K_{5,5}\), choosing two red vertices from one part and three from the other satisfies the bound but gives two copies of \(K_{2,3}\). Choosing one and four gives two stars \(K_{1,4}\), whose centres violate the bound.

Our approach is to allow the class sizes to vary and force balance along the way. Call a colouring \emph{good} if both classes induce pseudoforests, and define its \emph{cost} as the number of monochromatic edges. Suppose no good bisection exists. A good colouring and its colour reversal have opposite majorities. Any sequence of single-vertex flips between them must pass through a bisection, where the pseudoforest condition necessarily fails. How low can we keep the maximum cost along such a journey?

In Section~\ref{sec:desc} we show that a colouring can be repaired at decreasing cost, with the change of class sizes controlled by the excess edges in its components. At the least possible peak cost there is a colouring with two descending flips leading, after repair, to opposite majorities. A lower-cost walk between their outcomes, combined with the two repair paths, would contradict the choice of the peak. Section~\ref{sec:active} turns that observation into a degree count. At degree five the lower and upper bounds coincide.

The method builds on recent work on cubic graphs. For the relation to flows see Esperet, Mazzuoccolo and Tarsi~\cite{EMT}. Hao, Luo and M\'a\v cajov\'a~\cite[Lemma~3.1 and proof of Theorem~2.1]{HLM} use descending flips and a deletion count. Liu~\cite[\S3.1]{Liu} and independently Solganik, Yurov, Mamleev, Iarochkin and Shapko~\cite[\S\S1.2, 3--4]{SYM} analyse a mixed colouring of least cost and six colourings of a cubic star. We use Liu's observation that a walk below the critical cost may include uphill steps, and we adapt the arguments for vertex capacities in~\cite[\S\S3.2--3.5]{IMS}.

Here the count leaves a star or a \(K_{3,3}\). In Section~\ref{sec:star} we show that the star is forced and that its centre persists through a sequence of flips. This gives twenty colourings with the same exterior. Together they reveal five pairs of paths, one pair at each neighbour of the centre. The decisive question in Section~\ref{sec:end} is where the edges between the two colours can go. Answering it recovers the two pieces of Figure~\ref{fig:pieces}.

\section{Repair and the mixed level}\label{sec:desc}

\subsection{Two ways to measure a colouring}
Until Section~\ref{sec:finish}, let \(G\) be connected with all degrees in \(\{1,3,5\}\). Odd degrees ensure that no single flip preserves the cost. This lets us isolate the moments when a walk reaches its highest level. In Section~\ref{sec:finish} we pair vertices of even degree by adding edges. This is one reason to work with multigraphs even if the original graph is simple.

Write \(|V(G)|=2k\). For disjoint vertex sets \(S,T\), let \(e(S)\) count edges within \(S\) and \(e(S,T)\) edges between \(S\) and \(T\). Write \(\mu(x,y)\) for edge multiplicity. We identify a component with its vertex set when convenient.

A colouring \(\sigma=(R,B)\) partitions the vertices into red and blue classes of arbitrary sizes. Its cost \(c(\sigma)=e(R)+e(B)\) is easy to track under a flip. To see whether the colouring is good we must also know how these edges are distributed. A tree in one component cannot compensate for a second cycle in another. We therefore put
\[
 D(S)=\sum_{C\ \mathrm{component\ of}\ G[S]} \max\{e(C)-|C|,0\}.
\]
The \emph{excess} \(e(C)-|C|\) is \(-1\) for a tree and zero for a unicyclic component. Thus \(D(S)\) counts the fewest edges one must delete to get a pseudoforest. Indeed, in each component of positive excess one can keep a spanning tree and one additional edge, and no pseudoforest on those vertices has more edges. In particular this deletion number cannot increase on passing to a subgraph. A colouring is good precisely when \(D(R)=D(B)=0\).

\subsection{Descending flips}
Write \(\sigma^x\) for the colouring obtained by changing the colour of \(x\), and \(\sigma^{xy},\sigma^{xyz},\ldots\) for the results of several flips. At a vertex \(x\) of degree \(d_x=2q_x+1\), let \(\ell_x\) count the edges to its own colour and put \(a_x=\ell_x-q_x\). Flipping \(x\) changes the cost by
\begin{equation}\label{eq:flip}
 c(\sigma^x)-c(\sigma)=d_x-2\ell_x=1-2a_x.
\end{equation}
Call \(x\) \emph{active} if \(a_x\ge1\). Its flip is then \emph{descending}. The weight \(a_x\) will serve twice. It determines the saving \(2a_x-1\) in cost, and it bounds \(\ell_x-2\) from above since \(q_x\le2\). The latter quantity is what we sum to detect excess. We shall often use the following consequence.

\begin{equation}\label{eq:rule}
\begin{minipage}{.86\textwidth}
\emph{An active vertex has at most two edges to the other colour. An inactive vertex has at most two edges to its own colour.}
\end{minipage}
\end{equation}

\subsection{How far can repair move the balance?}
Starting with any colouring, we could keep lowering the cost until no vertex is active. Both colour classes would then have maximum degree at most two. For a bisection this can be wasteful. Even a tree can have many active vertices, yet it needs no repair. We flip only where there is positive excess.

\Needspace{5\baselineskip}
\begin{lemma}[Repair]\label{lem:repair}
From every colouring \((R,B)\) one can reach a good colouring by a sequence of descending flips, possibly empty, such that the final red class has size in the interval
\begin{equation}\label{eq:interval}
 [\,|R|-D(R),\ |R|+D(B)\,].
\end{equation}
\end{lemma}
\begin{proof}
Suppose a red component \(C\) has positive excess. Choose a cycle of \(C\). Some vertex \(x\) on it has at least three red edges, since otherwise that cycle would be the whole component. We claim that moving \(x\) to blue gives
\begin{equation}\label{eq:step}
 D(R\setminus\{x\})\le D(R)-1,\qquad D(B\cup\{x\})\le D(B)+1.
\end{equation}
Indeed, deleting one cycle edge at \(x\) leaves \(C\) connected and reduces its excess by one. The red graph with \(x\) removed is a subgraph of the resulting graph. On the blue side, delete \(D(B)\) edges to obtain a pseudoforest. We can add \(x\) as a leaf or an isolated vertex by discarding at most one further edge, since \(x\) has at most two edges to \(B\).

The flip lowers the cost. Since the red class loses one vertex, \eqref{eq:step} says exactly that the new interval in \eqref{eq:interval} lies inside the old one. The same holds with the colours reversed. The cost is a nonnegative integer, so iteration ends at a good colouring, whose interval consists of a single point.
\end{proof}

One unit of excess can pass from red to blue, leaving \(D(R)+D(B)\) unchanged. Cost ensures termination. Excess controls the final balance.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=5pt]}]
\begin{scope}
\node[rv] (a) at (0,0) {};
\node[rv,label={[label distance=2pt]left:\(x\)}] (x) at (1,.9) {};
\node[rv] (c) at (2,0) {};
\node[rv] (d) at (1,-.9) {};
\node[rv] (e) at (3,0) {};
\node[bv] (f) at (.2,2.1) {};
\node[bv] (g) at (1.8,2.1) {};
\draw[re] (a)--(x)--(c)--(d)--(a) (x)--(d) (c)--(e);
\draw[be] (f)--(g);
\draw[ce] (x)--(f) (x)--(g);
\node at (1.4,-1.7) {\(D(R)=1\), \(D(B)=0\), cost \(7\)};
\end{scope}
\draw[->,line width=.7pt] (3.9,.6)--node[above]{flip \(x\)}(5.5,.6);
\begin{scope}[xshift=63mm]
\node[rv] (a) at (0,0) {};
\node[bv,label={[label distance=2pt]left:\(x\)}] (x) at (1,.9) {};
\node[rv] (c) at (2,0) {};
\node[rv] (d) at (1,-.9) {};
\node[rv] (e) at (3,0) {};
\node[bv] (f) at (.2,2.1) {};
\node[bv] (g) at (1.8,2.1) {};
\draw[re] (a)--(d)--(c)--(e);
\draw[be] (f)--(g)--(x)--(f);
\draw[ce] (a)--(x)--(c) (x)--(d);
\node at (1.4,-1.7) {\(D(R)=D(B)=0\), cost \(6\)};
\end{scope}
\end{tikzpicture}
\caption{A repair step. Flipping \(x\) leaves a red forest and completes a blue cycle. To keep the drawing small we omit one pendant neighbour of the opposite colour at each of the three vertices shown with degree two. These three edges do not affect either count.}\label{fig:repair}
\end{figure}

\subsection{The mixed level}\label{ssec:mixed}
\emph{Assume until the end of Section~\ref{sec:end} that \(G\) has no good bisection.}
Give a good colouring the label \(-\) if \(|R|<k\) and \(+\) if \(|R|>k\). Lemma~\ref{lem:repair} supplies a good colouring, and interchanging its colours gives the opposite label.

Consider the cube of all colourings, with adjacent colourings differing by a single flip. Let \(m\) be the least integer such that a walk of cost at most \(m\) throughout joins two good colourings of opposite labels. This \emph{mixed level} exists since the cube is connected. A walk \emph{below} \(m\) has cost strictly less than \(m\) throughout.

\Needspace{5\baselineskip}
\begin{lemma}[Barrier]\label{lem:barrier}
Each component of the subgraph of colourings below \(m\) contains a good colouring, and all its good colourings have the same label.
\end{lemma}
\begin{proof}
From any vertex of the component, repair stays in the component. Two good colourings there with opposite labels would contradict the choice of \(m\).
\end{proof}

Give each colouring below \(m\) the label of its component. Even a colouring with exactly \(k\) red vertices can have a label. It records the side of \(k\) reached \emph{after repair}. The advantage of this definition is that a walk below \(m\) keeps its label even when some steps go uphill~\cite[\S3.1]{Liu}. In Section~\ref{sec:end} we shall need just such a step to undo a temporary flip.

A colouring of cost \(m\) is \emph{mixed} if it has two neighbours of smaller cost with opposite labels (Figure~\ref{fig:landscape}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=5pt]}]
\draw[->] (-.6,0)--(-.6,3.9) node[above] {cost};
\draw[densely dotted] (-.6,2.2)--(10.4,2.2);
\node[left] at (-.6,2.2) {\(m\)};
\draw[line width=1pt] plot[smooth,tension=.6] coordinates {(0,3.7) (.9,1.9) (2.2,.5) (3.3,1.0) (4.2,1.7) (5,2.2) (5.8,1.7) (6.7,1.0) (7.8,.5) (9.1,1.9) (10,3.7)};
\node[pt,label=above:{\(\sigma\) (mixed)}] at (5,2.2) {};
\node[pt,label={[label distance=1pt]left:\(\sigma^{u}\)}] at (4.2,1.7) {};
\node[pt,label={[label distance=1pt]right:\(\sigma^{v}\)}] at (5.8,1.7) {};
\node[pt] at (2.2,.5) {};
\node[pt] at (7.8,.5) {};
\node[align=center] at (2.2,-.15) {good, \(|R|<k\)};
\node[align=center] at (7.8,-.15) {good, \(|R|>k\)};
\node at (2.2,1.45) {label \(-\)};
\node at (7.8,1.45) {label \(+\)};
\draw[->] (4.05,1.45) to[bend left=12] (2.75,.62);
\draw[->] (5.95,1.45) to[bend right=12] (7.25,.62);
\end{tikzpicture}
\caption{Cost as height. No walk below \(m\) joins opposite labels. At a mixed colouring \(\sigma\), the flips at \(u\) and \(v\) both lower the cost, but subsequent repair leads to opposite sides of the desired balance.}\label{fig:landscape}
\end{figure}

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:mixed}
There is a mixed colouring.
\end{lemma}
\begin{proof}
Take a walk witnessing the choice of \(m\). By \eqref{eq:flip} every flip changes cost by an odd number. Hence the visits to level \(m\) are isolated, separated by stretches below \(m\) on each of which the label is constant.

We must check the ends of the walk. Suppose a good endpoint of cost \(m\) has \(r\) red vertices and the next step towards the interior flips a red vertex \(x\). Red remains a pseudoforest, and adding \(x\) to blue increases \(D(B)\) by at most one since \(x\) has at most two blue edges. By Lemma~\ref{lem:repair}, repair from this neighbour ends with \(r-1\) or \(r\) red vertices. Neither can cross to the other side of \(k\), since a good colouring with exactly \(k\) red vertices is excluded. A blue flip gives \(r\) or \(r+1\) instead.

Thus the first and last stretches below \(m\) have opposite labels. Between two successive stretches where the label changes lies a mixed colouring.
\end{proof}

\begin{table}[tb]
\centering\small
\begin{tabular}{@{}lp{111mm}@{}}
\toprule
Symbol & Role in the proof\\
\midrule
\(D(S)\) & fewest edges to delete from \(G[S]\) to obtain a pseudoforest\\
\(a_x\) & weight \(\ell_x-q_x\), positive precisely for a descending flip\\
\(m\) & first cost level connecting good colourings of opposite majorities\\
\(U,V\) & active vertices whose flips lead to a minority, respectively a majority, of the current active colour (Section~\ref{sec:active})\\
\(v,W\) & centre of a star and its five neighbours (Section~\ref{sec:star})\\
\(P_w,Q_w\) & red and blue exterior paths that \(w\in W\) can close into cycles\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{Notation for the proof of Theorem~\ref{thm:main}.}\label{tab:notation}
\end{table}

\section{The active vertices of a mixed colouring}\label{sec:active}
Fix a mixed colouring \(\sigma\). Its neighbours of smaller cost are the colourings \(\sigma^x\) with \(x\) active, and each of them has a label by Lemma~\ref{lem:barrier}. Say that two active vertices are \emph{opposed} if their flips have opposite labels. Since \(\sigma\) is mixed, there is at least one opposed pair.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:opposed}
Let \(u\) and \(v\) be opposed active vertices of a mixed colouring. Then \(u\) and \(v\) have the same colour, and
\begin{equation}\label{eq:opposed}
 \mu(u,v)\ge a_u+a_v-1 .
\end{equation}
In particular \(u\) and \(v\) are adjacent. Moreover all active vertices of a mixed colouring have the same colour.
\end{lemma}
\begin{proof}
The colouring \(\sigma^{uv}\) is adjacent to both \(\sigma^u\) and \(\sigma^v\). If its cost were less than \(m\), these three colourings would form a walk below \(m\) between opposite labels, contrary to Lemma~\ref{lem:barrier}. Hence \(c(\sigma^{uv})\ge m\).

In the sum of two single-flip costs, each edge \(uv\) has been counted twice, although flipping both ends leaves its status unchanged. Correcting for these edges gives
\[
 c(\sigma^{uv})-m=2-2a_u-2a_v+
 \begin{cases}
  2\mu(u,v)&\text{if the colours agree},\\
 -2\mu(u,v)&\text{otherwise}.
 \end{cases}
\]
Since \(a_u,a_v\ge1\), only the first case is possible, and it gives \eqref{eq:opposed}. Every other active vertex is opposed to at least one of \(u,v\), so all have the same colour.
\end{proof}

Call their common colour the \emph{active colour}. Divide the active vertices according to the outcome of repair after their flips.
\begin{itemize}
\item Put \(x\) in \(U\) if repair from \(\sigma^x\) gives a minority of the active colour.
\item Put \(x\) in \(V\) if it gives a majority of the active colour.
\end{itemize}
When red is active, the flips in \(U\) have label \(-\) and those in \(V\) have label \(+\). When blue is active the labels reverse. Either way, \(U,V\) are nonempty and opposed pairs have one vertex in each. This convention will keep \(u\in U\) and \(v\in V\) in their respective sets when we flip them together (Lemma~\ref{lem:pivot}).

Suppose red is active. Each \(u\in U\) takes one vertex out of red, yet repair must still be able to produce a red minority. How much excess must survive the loss of \(u\)? The answer will force the degrees of \emph{all} active vertices.

\Needspace{5\baselineskip}
\begin{lemma}[Local structure]\label{lem:structure}
Let \(\sigma=(R,B)\) be a mixed colouring with active colour red. Then the following hold.
\begin{itemize}
\item[(a)] \(|R|=k+1\).
\item[(b)] \(|U|=3\) and \(1\le|V|\le3\).
\item[(c)] Every active vertex has degree five and weight one. It has exactly three red edges and two edges to blue vertices.
\item[(d)] The set \(U\) is independent.
\item[(e)] The red neighbours of each \(v\in V\) are exactly the three members of \(U\), each joined to \(v\) by a single edge.
\item[(f)] \(D(R\setminus\{u\})=1\) for every \(u\in U\).
\end{itemize}
\end{lemma}
\begin{proof}
Write \(r=|R|\) and \(A=\sum_{x\in U}a_x\). We bound \(A\) from both sides. After any \(u\in U\) is removed, the remaining members of \(U\) must account for some positive red excess. This gives a lower bound on \(A\). For an upper bound, count the edges from \(U\) to a single vertex of \(V\).

\emph{Why positive excess remains.} All blue vertices are inactive. By \eqref{eq:rule} the blue graph has maximum degree at most two, so \(D(B)=0\). For \(v\in V\), flipping \(v\) raises the blue excess by at most one, as in Lemma~\ref{lem:repair}. Repairing \(\sigma^v\) therefore gives a good colouring with at most \((r-1)+1=r\) red vertices. Its label is \(+\), so \(r\ge k+1\).

Now let \(u\in U\). Repairing \(\sigma^u\) gives a good colouring with at least \(r-1-D(R\setminus\{u\})\) red vertices. Its label is \(-\), so this lower bound is at most \(k-1\). Thus
\begin{equation}\label{eq:loss}
 D(R\setminus\{u\})\ge r-k\ge1\qquad(u\in U).
\end{equation}

\emph{The lower bound.} In \(G[R\setminus\{u\}]\), which vertices can have degree greater than two? Inactive vertices already had red degree at most two. Each \(v\in V\) has lost at least \(a_u+a_v-1\) edges by \eqref{eq:opposed}, so its remaining red degree is at most
\[
 (q_v+a_v)-(a_u+a_v-1)=q_v+1-a_u\le2.
\]
Only the vertices \(x\in U\setminus\{u\}\) remain, and each has red degree at most \(2+a_x\). Summing degree minus two over the components of positive excess gives twice their total excess. Hence
\begin{equation}\label{eq:surplus}
 2\le 2(r-k)\le 2D(R\setminus\{u\})\le A-a_u \qquad (u\in U).
\end{equation}

\emph{The upper bound.} Fix \(v\in V\). Each \(x\in U\) sends at least \(a_x+a_v-1\) edges to \(v\) by \eqref{eq:opposed}. Counting these among the red edges at \(v\) gives
\begin{equation}\label{eq:capacity}
 A+|U|(a_v-1)\le\ell_v\le a_v+2 \qquad (v\in V).
\end{equation}

\emph{Equality.} Since every active weight is at least one, \eqref{eq:surplus} and \eqref{eq:capacity} give, for every \(u\in U\) and \(v\in V\),
\[
 3\le 2+a_u\le A\le 3-(|U|-1)(a_v-1)\le 3.
\]
Thus \(a_u=1\) for every \(u\in U\), and \(A=3\) gives \(|U|=3\). Now the same chain forces \(a_v=1\) for every \(v\in V\).

Equality in \eqref{eq:capacity} gives \(\ell_v=3\) and \(q_v=2\). The three edges from \(v\) to \(U\), one to each member, account for all its red edges. Since \(\ell_u=q_u+1\le3\), we have \(|V|\le3\).

Equality in \eqref{eq:surplus} gives \(r=k+1\) and \(D(R\setminus\{u\})=1\). Both remaining vertices \(x\in U\setminus\{u\}\) must contribute one to the sum of degree minus two. Each therefore still has red degree three after \(u\) is removed. Thus each has \(q_x=2\), hence degree five in \(G\), and neither was adjacent to \(u\). Since \(u\) was arbitrary, \(U\) is independent.
\end{proof}
For \(u\in U\) and \(v\in V\), both \(\sigma^u\) and \(\sigma^v\) are balanced. Their labels differ because repair leaves too few red vertices in the first case and too many in the second.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\node[rv,label=below:\(v\)] (v) at (0,0) {};
\foreach \i/\x in {1/-1.9,2/0,3/1.9}{
  \node[rv,label={[label distance=0pt]right:\(u_\i\)}] (u\i) at (\x,1.5) {};
  \draw[re] (v)--(u\i);
  \draw[re] (u\i) .. controls +(125:1.7) and +(55:1.7) .. (u\i);
  \draw[ce] (u\i)--++(200:.55) (u\i)--++(170:.55);
}
\node[bv] (p) at (-.7,-1.0) {};
\node[bv] (q) at (.7,-1.0) {};
\draw[ce] (v)--(p) (v)--(q);
\node at (0,-1.8) {(a) a star, \(V=\{v\}\)};
\end{scope}
\begin{scope}[xshift=72mm]
\foreach \i/\x in {1/-1.5,2/0,3/1.5}{
  \node[rv,label=above:\(u_\i\)] (u\i) at (\x,1.5) {};
  \node[rv,label=below:\(v_\i\)] (v\i) at (\x,0) {};
}
\foreach \i in {1,2,3}{\foreach \j in {1,2,3}{\draw[re] (u\i)--(v\j);}}
\foreach \i in {1,2,3}{
  \draw[ce] (u\i)--++(160:.5) (u\i)--++(20:.5);
  \draw[ce] (v\i)--++(200:.5) (v\i)--++(-20:.5);}
\node at (0,-1.8) {(b) \(K_{3,3}\)};
\end{scope}
\end{tikzpicture}
\caption{The two possible active graphs. Each loop in (a) depicts a cycle through \(u_i\) avoiding \(v\). Grey edges lead to blue vertices.}\label{fig:local}
\end{figure}

Equality in Lemma~\ref{lem:opposed} gives a way to produce more mixed colourings. Call the simultaneous flip of an opposed pair a \emph{pivot}.

\Needspace{5\baselineskip}
\begin{lemma}[Pivot]\label{lem:pivot}
Pivoting at \(u\in U\), \(v\in V\) gives a mixed colouring with the other active colour. The vertices \(u,v\) remain in \(U,V\), respectively.
\end{lemma}
\begin{proof}
Take red active and put \(\tau=\sigma^{uv}\). Each flip saves one and the correction for the shared edge is two, so \(c(\tau)=m\). The neighbours \(\tau^u=\sigma^v\) and \(\tau^v=\sigma^u\) have cost \(m-1\) and labels \(+\) and \(-\), respectively. Thus \(\tau\) is mixed with blue active. The labels now indicate a blue minority and a blue majority, in that order.
\end{proof}

Can \(|V|\) be two? The unit of excess left after deleting \(u\) rules this out.

\Needspace{5\baselineskip}
\begin{lemma}[Star or \(K_{3,3}\)]\label{lem:two}
If red is active, one of the following holds (Figure~\ref{fig:local}).
\begin{itemize}
\item[(i)] \(|V|=3\), and \(U\cup V\) is the vertex set of a component of \(G[R]\) isomorphic to \(K_{3,3}\).
\item[(ii)] \(V=\{v\}\). The active vertices induce a star with centre \(v\) and leaves \(U\). The graph \(G[R\setminus\{v\}]\) has maximum degree at most two, and the three members of \(U\) lie on three distinct components of it, each of which is a cycle.
\end{itemize}
\end{lemma}
\begin{proof}
If \(|V|=3\), all three red edges at every vertex of \(U\) go to \(V\), giving (i). Otherwise let \(H=G[R\setminus V]\). It has maximum degree at most two and each member of \(U\) has degree \(3-|V|\) in \(H\).

Delete \(u\in U\) and denote the other two members by \(u',u''\). To pass from \(H-u\) to \(G[R\setminus\{u\}]\), we restore the vertices of \(V\), each with one edge to \(u'\) and one to \(u''\). Each restored vertex contributes two edges and one vertex. Consequently the component formed has excess
\[
 |V|-p,\qquad
 p=\text{number of distinct path components of \(H-u\) meeting \(\{u',u''\}\)}.
\]
Here each old path contributes \(-1\) and each old cycle contributes zero. No other component can have positive excess, so \(|V|-p=1\) by Lemma~\ref{lem:structure}(f).

If \(|V|=2\), the independent vertices of \(U\) have degree one in \(H\), so \(u',u''\) still have degree one in \(H-u\). Since \(p=1\), they must be the two ends of the same path. This would put every pair of the three degree-one vertices in the same path component of \(H\), which is impossible.

If \(|V|=1\), then \(p=0\). Both \(u'\) and \(u''\) lie on cycle components of \(H-u\). These are also components of \(H\), since \(H\) has maximum degree two. In particular their cycles avoid \(u\). Varying \(u\) shows that all three lie on separate cycles, giving (ii).
\end{proof}

\section{A star and its twenty colourings}\label{sec:star}
Call a mixed colouring of type (ii) in Lemma~\ref{lem:two} a \emph{star} with \emph{centre} \(v\). We want to vary the colours near one vertex while leaving the rest of the graph fixed. A pivot offers a way to do this, provided the same vertex can serve as centre again.

\Needspace{5\baselineskip}
\begin{lemma}[Persistence]\label{lem:persists}
Every mixed colouring is a star. Pivoting at its centre and any leaf gives a star with the same centre.
\end{lemma}
\begin{proof}
Start with \emph{any} mixed colouring \(\sigma=(R,B)\), with red active, and fix \(v\in V\). We shall show that all three pivots at \(v\) give stars centred at \(v\). This will also settle the type of \(\sigma\), since we can pivot back.

Let \(p,q\) be the ends of the two edges from \(v\) to \(B\). For each \(u\in U\), the pivot \(\tau_u=\sigma^{uv}\) is mixed with active colour blue and \(v\in V_{\tau_u}\). By Lemma~\ref{lem:structure}(e) the three blue neighbours of \(v\) in \(\tau_u\) are distinct. Thus \(p\ne q\) and
\[
 U_{\tau_u}=\{u,p,q\}.
\]
Which of the two pictures in Figure~\ref{fig:local} appears after the pivot? This can be read off from the positions of \(p,q\) in the \emph{original} graph \(G[B]\).
\begin{itemize}
\item If \(\tau_u\) is a star, its centre is \(v\). After deleting \(v\) from the new blue graph, \(u,p,q\) lie on three distinct cycle components of \(G[B\cup\{u\}]\). Deleting \(u\) leaves \(p,q\) in different components of \(G[B]\).
\item If \(\tau_u\) has a blue \(K_{3,3}\), the side opposite \(\{u,p,q\}\) consists of \(v\) and the two original blue neighbours \(s,t\) of \(u\). Thus \(psqt\) is a cycle in \(G[B]\), and \(p,q\) lie in the same component.
\end{itemize}
The test is independent of \(u\), so all three pivots have the same type.

Suppose they all give \(K_{3,3}\). For each \(u\), both its original blue neighbours are blue neighbours of \(p\) in \(\sigma\). As \(p\) was inactive, it had at most two blue edges. Hence the pair \(s,t\) is common to all three choices of \(u\). It follows that \(v,s,t\) have all five neighbours in common, namely
\[
 N=U\cup\{p,q\}.
\]
This set is independent. Indeed \(U\) is independent and the only neighbours in \(B\) of any member of \(N\) are \(s,t\). Each member has degree five by Lemma~\ref{lem:structure} applied after a pivot in which it is active. Its two edges outside the eight vertices therefore go to red vertices.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=5pt]}]
\foreach \panel/\shift in {0/0,1/7.7}{
\begin{scope}[xshift=\shift cm]
\foreach \n/\xx in {v/1.1,s/3.45,t/4.85} \coordinate (\n) at (\xx,1.8);
\foreach \n/\xx in {a/0,b/1.22,c/2.44,p/3.96,q/5.18} \coordinate (\n) at (\xx,0);
\ifnum\panel=0
 \foreach \i in {s,t} \foreach \j in {a,b,c} \draw[ce] (\i)--(\j);
 \foreach \j in {p,q} \draw[ce] (v)--(\j);
 \foreach \j in {a,b,c} \draw[re] (v)--(\j);
 \foreach \i in {s,t} \foreach \j in {p,q} \draw[be] (\i)--(\j);
 \node[rv] at (v) {};
 \foreach \i in {s,t,p,q} \node[bv] at (\i) {};
 \foreach \i in {a,b,c} \node[rv] at (\i) {};
 \node at (2.59,-.95) {Four red, four blue};
\else
 \foreach \i in {v,s,t} \foreach \j in {a,b,c,p,q} \draw[ce,line width=.6pt] (\i)--(\j);
 \foreach \i in {v,s,t} \node[rv] at (\i) {};
 \foreach \i in {a,b,c,p,q} \node[bv] at (\i) {};
 \node at (2.59,-.95) {Three red, five blue};
\fi
\foreach \i in {v,s,t} \node[above=1mm] at (\i) {\(\i\)};
\foreach \i/\lab in {a/u_1,b/u_2,c/u_3,p/p,q/q} \node[below=1mm] at (\i) {\(\lab\)};
\end{scope}}
\draw[->,line width=.75pt] (5.65,.9)--(7.16,.9);
\end{tikzpicture}
\caption{The recolouring in Lemma~\ref{lem:persists}. The bottom row is \(N\), with \(U=\{u_1,u_2,u_3\}\). All edges leaving the picture go from the bottom row to red vertices.}\label{fig:eight}
\end{figure}

Colour \(v,s,t\) red and \(N\) blue (Figure~\ref{fig:eight}). The number of red vertices drops from \(k+1\) to \(k\), and every edge incident with these eight vertices now crosses the bisection. Each originally inactive vertex outside the picture still has at most two edges to its own colour. The only possible originally active vertices outside are in \(V\setminus\{v\}\), and all their red edges went to \(U\), now blue. Thus both classes have maximum degree at most two, a contradiction.

We have shown for every mixed colouring and every \(v\in V\) that each pivot at \(v\) gives a star centred at \(v\). By Lemma~\ref{lem:pivot}, \(v\) stays in \(V\) through the pivot. Applying the conclusion to the reverse pivot proves that \(\sigma\) itself is such a star.
\end{proof}

\subsection{Choosing the leaves}
Fix a mixed colouring \(\sigma_0\) with active colour red, using Lemma~\ref{lem:mixed} and reversing colours if necessary. Let \(v\) be its centre. By Lemma~\ref{lem:persists} and its proof, \(v\) has five distinct neighbours, three red and two blue. Write \(W=N(v)\) and let \(R_0,B_0\) be the red and blue vertices outside \(\{v\}\cup W\). Both sets have \(k-3\) vertices.

A pivot at \(v\) changes its colour and that of one of its three like-coloured neighbours. The new leaves are exactly the three neighbours that now agree with \(v\). Pivot first with a red neighbour \(w\) and then with an originally blue neighbour \(w'\). This returns \(v\) to red and replaces \(w\) by \(w'\) in the red triple (Figure~\ref{fig:exchange}). Such replacements reach every triple. To obtain a prescribed blue triple, start with two of its members blue and pivot at \(v\) with the third. We have proved the following.

\begin{equation}\label{eq:twenty}
\begin{minipage}{.88\textwidth}
\emph{For every set \(T\) of three members of \(W\), colour \(v\) and \(T\) with one colour, \(W\setminus T\) with the other, \(R_0\) red and \(B_0\) blue. This colouring is a star with centre \(v\), its active colour is the colour of \(v\), and its set \(U\) is \(T\).}
\end{minipage}
\end{equation}

There are \(2\binom53=20\) such stars. Call a star red or blue according to the colour of its centre. We can now put any two neighbours of \(v\) in the triple, or leave both out, while keeping the exterior fixed.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>={Stealth[length=5pt]}]
\begin{scope}
\node[rv] (v) at (0,0) {};
\foreach \i/\s/\e in {1/rv/re,2/rv/re,3/rv/re,4/bv/ce,5/bv/ce}{
  \pgfmathsetmacro\a{90-72*(\i-1)}
  \node[\s] (w\i) at (\a:1.15) {};
  \draw[\e] (v)--(w\i);
  \node at (\a:1.6) {\(w_\i\)};}
\node at (0,-2.1) {\(U=\{w_1,w_2,w_3\}\)};
\end{scope}
\draw[->,line width=.7pt] (1.95,0)--node[above]{pivot \(v,w_1\)}(3.45,0);
\begin{scope}[xshift=54mm]
\node[bv] (v) at (0,0) {};
\foreach \i/\s/\e in {1/bv/be,2/rv/ce,3/rv/ce,4/bv/be,5/bv/be}{
  \pgfmathsetmacro\a{90-72*(\i-1)}
  \node[\s] (w\i) at (\a:1.15) {};
  \draw[\e] (v)--(w\i);
  \node at (\a:1.6) {\(w_\i\)};}
\node at (0,-2.1) {\(U=\{w_1,w_4,w_5\}\)};
\end{scope}
\draw[->,line width=.7pt] (7.35,0)--node[above]{pivot \(v,w_4\)}(8.85,0);
\begin{scope}[xshift=108mm]
\node[rv] (v) at (0,0) {};
\foreach \i/\s/\e in {1/bv/ce,2/rv/re,3/rv/re,4/rv/re,5/bv/ce}{
  \pgfmathsetmacro\a{90-72*(\i-1)}
  \node[\s] (w\i) at (\a:1.15) {};
  \draw[\e] (v)--(w\i);
  \node at (\a:1.6) {\(w_\i\)};}
\node at (0,-2.1) {\(U=\{w_2,w_3,w_4\}\)};
\end{scope}
\end{tikzpicture}
\caption{Two pivots at the centre \(v\) replace \(w_1\) by \(w_4\) in the red triple. Only \(v\) and its neighbours are shown. Nothing else changes colour.}\label{fig:exchange}
\end{figure}

\subsection{The two systems of paths}
In any one red star we see three cycles through its leaves after deleting \(v\). Allowing each neighbour to play the role of a leaf reveals five red paths. The same exterior also supports five blue paths.

\Needspace{5\baselineskip}
\begin{lemma}[Paths]\label{lem:paths}
Let \(v\), \(W\), \(R_0\), \(B_0\) be as above.
\begin{itemize}
\item[(a)] \(W\) is independent. Each \(w\in W\) sends two edges to \(R_0\) and two to \(B_0\).
\item[(b)] Both exterior graphs \(G[R_0]\) and \(G[B_0]\) have maximum degree at most two.
\item[(c)] The edges from \(w\) to \(R_0\) go to the ends of a path component \(P_w\) of \(G[R_0]\). Those to \(B_0\) go to the ends of a path component \(Q_w\) of \(G[B_0]\). A one-vertex path receives both edges at its sole vertex. The five \(P_w\) are distinct, as are the five \(Q_w\).
\item[(d)] No exterior vertex is adjacent to \(v\) or to two members of \(W\).
\item[(e)] Each end of \(P_w\) has degree five with three edges to \(B_0\), and each end of \(Q_w\) has degree five with three edges to \(R_0\).
\end{itemize}
\end{lemma}
\begin{proof}
Any two members of \(W\) occur together in a red triple by \eqref{eq:twenty}. Since the triple is independent, so is \(W\). In a red triple each leaf has three red edges, one to \(v\), and two edges to blue vertices. This proves (a). Every exterior vertex is inactive, giving (b).

\Needspace{7\baselineskip}
In a red star with triple \(T\), the members of \(T\) lie on distinct cycle components of \(G[R_0\cup T]\) by Lemma~\ref{lem:two}(ii). Deleting \(T\) opens these cycles into path components of \(G[R_0]\). The two edges from \(w\in T\) to \(R_0\) determine its path \(P_w\) independently of \(T\). Any two paths are distinct because we can put their two leaves in the same triple. Blue stars give the \(Q_w\) in the same way. This proves (c), and (d) follows since \(N(v)=W\) and the paths of each colour are disjoint.

For (e), take an end \(x\) of \(P_w\) and a red star with leaf \(w\). On the cycle through \(w\), \(x\) has exactly two red edges, even if \(P_w\) is a single vertex. Inactivity gives \(2=\ell_x\le q_x\le2\), so \(d_x=5\). By (d) all three remaining edges go to \(B_0\). Interchange the colours for \(Q_w\).
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,scale=1.2]
\node[rv] (v) at (0,0) {};
\node at (54:.36) {\(v\)};
\foreach \i/\s/\e/\ep/\eq in {1/rv/re/re/ce,2/rv/re/re/ce,3/rv/re/re/ce,4/bv/ce/ce/be,5/bv/ce/ce/be}{
  \pgfmathsetmacro\a{90-72*(\i-1)}
  \node[\s] (w\i) at (\a:1.3) {};
  \draw[\e] (v)--(w\i);
  \node[rv] (pa\i) at (\a+10:2.65) {};
  \node[rv] (pb\i) at (\a+21:2.9) {};
  \node[rv] (pc\i) at (\a+32:2.65) {};
  \draw[re] (pa\i)--(pb\i)--(pc\i);
  \node[bv] (qa\i) at (\a-10:2.65) {};
  \node[bv] (qb\i) at (\a-21:2.9) {};
  \node[bv] (qc\i) at (\a-32:2.65) {};
  \draw[be] (qa\i)--(qb\i)--(qc\i);
  \draw[\ep] (w\i)--(pa\i) (w\i)--(pc\i);
  \draw[\eq] (w\i)--(qa\i) (w\i)--(qc\i);
  \node at (\a+17:1.05) {\(w_\i\)};
}
\node[text=cred] at (111:3.4) {\(P_{w_1}\)};
\node[text=cblue] at (69:3.4) {\(Q_{w_1}\)};
\end{tikzpicture}

\caption{The red star with leaves \(w_1,w_2,w_3\). A red \(w_i\) closes \(P_{w_i}\) into a red cycle. When blue, it closes \(Q_{w_i}\) into a blue cycle. The lengths of the paths are still unknown. Edges between \(R_0\) and \(B_0\) are omitted.}\label{fig:paths}
\end{figure}

\section{An exchange at two path ends}\label{sec:end}
Figure~\ref{fig:paths} omits the edges between \(R_0\) and \(B_0\). Where can they go? Fix an end \(x\) of \(P_w\). It sends three edges to \(B_0\), and we want to show that all three go to ends of \(Q_w\). For the moment, let \(y\) be any neighbour of \(x\) in \(B_0\).

\emph{Why exchange \(x\) and \(y\)?} Take a red star \(\sigma\) with \(w\) red. If exchanging \(x,y\) gives another red star with the same leaves, then \(w\) must still have three red edges. It loses the edges to \(x\), so it must gain just as many edges to \(y\). In particular \(y\) must be an end of \(Q_w\).

\emph{How can we recognise another star?} To show that \(\sigma^{xy}\) is mixed, we shall perform the exchange starting from two neighbours of \(\sigma\) with opposite labels. Both cost \(m-1\). Flipping \(x\) costs one and would bring us straight back to \(m\), where Lemma~\ref{lem:barrier} no longer applies. So on each walk we first make an extra descending flip away from \(x,y\), exchange \(x,y\), and undo the extra flip. The freedom to choose the red triple makes both walks possible.

\Needspace{7\baselineskip}
\begin{setting}\label{set:end}
Let \(x\) be an end of \(P_w\) for \(w\in W\), and let \(y\in B_0\) be a neighbour of \(x\). Write \(b=\deg_{G[B_0]}(y)\) and \(\mu=\mu(x,y)\).
Of the four members of \(W\setminus\{w\}\), none is adjacent to \(x\) and at most one is adjacent to \(y\), by Lemma~\ref{lem:paths}(d). Choose three, \(u,u',w'\), adjacent to neither. By \eqref{eq:twenty} we can take the red star \(\sigma\) whose red triple is \(U=\{w,u,u'\}\). Thus \(w'\) is blue. Since all neighbours of \(v\) are in \(W\), we have
\begin{equation}\label{eq:blind}
 \text{neither \(x\) nor \(y\) is adjacent to any of the vertices \(v,u,u',w'\).}
\end{equation}
\end{setting}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\node[rv] (v) at (0,0) {};
\node at (-.35,0) {\(v\)};
\node[rv,label=above:\(u\)] (u) at (72:1.7) {};
\node[rv,label=above:\(u'\)] (u2) at (144:1.7) {};
\node[rv,label=above:\(w\)] (w) at (0:1.7) {};
\node[bv,label=below:\(w'\)] (w1) at (288:1.7) {};
\node[bv] (w2) at (216:1.7) {};
\draw[re] (v)--(u) (v)--(u2) (v)--(w);
\draw[ce] (v)--(w1) (v)--(w2);
\node[rv,label=above:\(x\)] (x) at (3.4,0) {};
\draw[re] (w)--(x);
\draw[re] (x)--(4.4,0);
\node at (4.85,0) {\(\cdots\)};
\node[text=cred] at (4.6,.42) {\(P_w\)};
\node[bv,label=below:\(y\)] (y) at (3.4,-1.6) {};
\draw[ce] (x) to[bend left=14] (y) (x) to[bend right=14] (y);
\node[right] at (3.65,-.75) {\(\mu\) edges};
\draw[black!60,densely dotted,line width=.9pt] (w)--node[fill=white,inner sep=1pt]{\( ? \)} (y);
\node[bv] (y1) at (4.9,-1.6) {};
\draw[be] (y)--(y1);
\node[right] at (5.05,-1.6) {\(b\) edges inside \(B_0\)};
\end{tikzpicture}
\caption{Setting~\ref{set:end} with \(\mu=2\) and \(b=1\). We may flip \(u,u',v,w'\) without changing the colours seen by \(x\) or \(y\). The dotted segment marks the question of whether \(w\) is adjacent to \(y\).}\label{fig:setting}
\end{figure}

Once \(x\) turns blue, \(y\) has \(b+\mu\) blue edges into \(B_0\cup\{x\}\). If there are at least three, flipping \(y\) saves at least the unit of cost spent on \(x\). Could it save more? For related walks see Liu \cite[\S3.1 and Lemma~3.2]{Liu} and Iarochkin et al.\ \cite[Lemmas~3.2 and 3.5]{IMS}.

\Needspace{5\baselineskip}
\begin{lemma}[Exchange]\label{lem:exchange}
In Setting~\ref{set:end} suppose that \(b+\mu\ge3\). Then the following hold.
\begin{itemize}
\item[(a)] \(b+\mu=3\) and \(d_y=5\).
\item[(b)] \(\mu(w,y)=\mu(w,x)\).
\item[(c)] The colouring \(\sigma^{xy}\) is again a red star with centre \(v\) and with the same triple \(U=\{w,u,u'\}\).
\end{itemize}
\end{lemma}
\begin{proof}
\emph{The cost of the exchange.} In \(\sigma\), \(x\) has degree five and two red edges by Lemma~\ref{lem:paths}(e). Flipping \(x\) therefore costs one. Now \(y\) has \(\ell_y+\mu\) blue edges, where \(\ell_y\) counts its blue edges in \(\sigma\). Since \(\ell_y\ge b\) and \(d_y\le5\), the total change is
\begin{equation}\label{eq:change}
 \Delta:=c(\sigma^{xy})-m
       =1+d_y-2(\ell_y+\mu)\le6-2(b+\mu)\le0.
\end{equation}

\Needspace{13\baselineskip}
\emph{Two walks below \(m\).} The colourings \(\sigma^u,\sigma^v\) have opposite labels \(-,+\) and cost \(m-1\). One more flip takes each to \(m-2\).
\begin{itemize}
\item In \(\sigma^u\), flip \(u'\). It still has three red edges, since \(W\) is independent.
\item In \(\sigma^v\), flip \(w'\). It now has three blue edges, two to \(B_0\) and one to \(v\).
\end{itemize}
Now flip \(x\), flip \(y\), and undo the extra flip. By \eqref{eq:blind} these steps cost \(1\), \(\Delta-1\) and \(1\) on either walk. The last row records the cost of each colouring.
\begin{equation}\label{eq:walks}
\setlength{\arraycolsep}{3.5pt}
\begin{array}{r@{\quad}ccccccccc}
 - & \sigma^u &\xrightarrow{\,u'\,}& \sigma^{uu'} &\xrightarrow{\,x\,}& \sigma^{uu'x}
      &\xrightarrow{\,y\,}& \sigma^{uu'xy} &\xrightarrow{\,u'\,}& \sigma^{uxy}\\[4pt]
 + & \sigma^v &\xrightarrow{\,w'\,}& \sigma^{vw'} &\xrightarrow{\,x\,}& \sigma^{vw'x}
      &\xrightarrow{\,y\,}& \sigma^{vw'xy} &\xrightarrow{\,w'\,}& \sigma^{vxy}\\[5pt]
 \text{cost} & m-1&&m-2&&m-1&&m-2+\Delta&&m-1+\Delta
\end{array}
\end{equation}
Since \(\Delta\le0\), every cost in the last row is less than \(m\). By Lemma~\ref{lem:barrier}, each walk keeps its initial label. Thus \(\sigma^{uxy}\) has label \(-\) and \(\sigma^{vxy}\) has label \(+\).

\Needspace{7\baselineskip}
\emph{Why the exchange preserves the cost.} Both walks end at neighbours of \(\sigma^{xy}\). If \(\Delta<0\), one could pass between these opposite labels through \(\sigma^{xy}\) below \(m\). Thus \(\Delta=0\), and equality in \eqref{eq:change} gives \(b+\mu=3\), \(d_y=5\) and \(\ell_y=b\), proving (a). The two endpoints now show that \(\sigma^{xy}\) is mixed.

\emph{Recovering the star.} In \(\sigma^{xy}\), the vertices \(u,v\) are red and active, with flip labels \(-,+\), respectively. Thus \(v\in V\), so by Lemma~\ref{lem:persists} this is a red star centred at \(v\). Its leaves are the three red neighbours of \(v\), still \(w,u,u'\). This proves (c).

Now \(w\) has three red edges both before and after the exchange. It loses the edges to \(x\) and gains those to \(y\), so \(\mu(w,x)=\mu(w,y)\), proving (b).
\end{proof}

What if \(b+\mu<3\) at every neighbour of \(x\) in \(B_0\)? The three edges must then reach more than one path, giving a good bisection directly.

\Needspace{5\baselineskip}
\begin{lemma}[One path]\label{lem:singlepath}
Let \(w\in W\) and let \(x\) be an end of \(P_w\). Then every edge from \(x\) to \(B_0\) goes to an end of \(Q_w\). Moreover \(P_w\) is a single vertex if and only if \(Q_w\) is a single vertex.
\end{lemma}
\begin{proof}
For each neighbour \(y\in B_0\) of \(x\) write \(b,\mu\) as in Setting~\ref{set:end}.

\emph{Only path ends are possible.} If \(b=2\), then \(b+\mu\ge3\), so Lemma~\ref{lem:exchange}(b) gives \(\mu(w,y)=\mu(w,x)\ge1\). But every neighbour of \(w\) in \(B_0\) is an end of \(Q_w\), with \(b\le1\). Thus \(b\le1\) for every such \(y\).

\emph{The three edges meet only one path.} Suppose they reach \(j\ge2\) different path components. Adding \(x\) joins these paths into a component of excess \(3-1-j\le0\). This gives us \(k-2\) blue vertices. Can we find two more?

Of the four paths \(Q_{w'}\) with \(w'\ne w\), at most three meet a neighbour of \(x\). Choose \(w'\) whose path is untouched and put
\[
 B'=B_0\cup\{x,w',v\},\qquad
 R'=(R_0\setminus\{x\})\cup(W\setminus\{w'\}).
\]
In \(B'\), the vertex \(w'\) closes \(Q_{w'}\) into a cycle and \(v\) is a leaf at \(w'\). Neither is adjacent to \(x\), so the blue graph is a pseudoforest. On the red side \(G[R_0\cup W]\) is already a pseudoforest, since each member of \(W\) closes a different path. Its subgraph \(G[R']\) is one too. This gives a good bisection, a contradiction.

\emph{Which path?} If the path is a singleton \(y\), we have \(b=0\) and \(\mu=3\). Otherwise one end \(y\) receives at least two edges and has \(b=1\). In either case \(b+\mu\ge3\), so \(\mu(w,y)=\mu(w,x)\ge1\) by Lemma~\ref{lem:exchange}(b). The path must therefore be \(Q_w\). Each multiplicity is two for a singleton path and one otherwise, proving the last assertion.
\end{proof}

This already rules out a simple counterexample with all degrees odd. The three edges from \(x\) to \(B_0\) have at most two possible ends. The parallel edges force the rest of the graph.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:necessity}
Let \(G\) be connected with all degrees in \(\{1,3,5\}\). If \(G\) has no good bisection, then \(G\cong F_j\) for some \(0\le j\le5\).
\end{proposition}
\begin{proof}
Take a red star with centre \(v\), and use the notation of Section~\ref{sec:star}. Fix \(w\in W\). We show that \(w\), \(P_w\) and \(Q_w\) form a piece of type A or B. By Lemma~\ref{lem:singlepath} there are two cases.

\emph{Case 1. \(P_w\) and \(Q_w\) are single vertices \(x\) and \(y\).} Then \(\mu(w,x)=\mu(w,y)=2\), and the three edges from \(x\) to \(B_0\) go to \(y\). This is type A.

\emph{Case 2. Both paths have distinct ends.} Write \(x,x'\) for the ends of \(P_w\) and \(y,y'\) for those of \(Q_w\). By Lemmas~\ref{lem:paths}(e) and~\ref{lem:singlepath}, the edges between the two pairs give degree three at each end. No multiplicity can be three, since \(b=1\) in Lemma~\ref{lem:exchange}(a). Thus, after relabelling,
\begin{equation}\label{eq:matrix}
 \mu(x,y)=\mu(x',y')=2,\qquad \mu(x,y')=\mu(x',y)=1 .
\end{equation}

To see why both paths must be single edges, watch the two ends that stay in place in Figure~\ref{fig:typeB}. Choose the red star of Setting~\ref{set:end} for \(x,y\). Here \(b=1\) and \(\mu=2\), so Lemma~\ref{lem:exchange} gives another red star after exchanging \(x,y\). Now \(x'\) has red neighbours \(w\) and \(y\). It is inactive, so it cannot also retain its old neighbour on \(P_w\). Only \(x\) left red. Hence that neighbour was \(x\), and \(P_w=xx'\).

Pivot at \(v,w\) to obtain a blue star without changing any exterior colours. The inactive vertex \(y'\) now has blue neighbours \(w\) and \(x\). Its old neighbour on \(Q_w\) must have been \(y\), the only exterior vertex that left blue. Hence \(Q_w=yy'\). Together with \eqref{eq:matrix} this gives type B.

In both cases \(wv\) is the only edge leaving the piece, since all degrees are accounted for. The five pieces are disjoint by Lemma~\ref{lem:paths}(c). Together with \(v\) they exhaust \(G\) by connectivity.
\end{proof}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\node[rv,label=left:\(w\)] (w) at (0,0) {};
\node[rv,label=above:\(x\)] (x) at (1.6,1.1) {};
\node[rv,label=above:\(x'\)] (x2) at (3.4,1.1) {};
\node[bv,label=below:\(y\)] (y) at (1.6,-1.1) {};
\node[bv,label=below:\(y'\)] (y2) at (3.4,-1.1) {};
\draw[re] (w)--(x) (w)--(x2);
\draw[ce] (w)--(y) (w)--(y2);
\draw[re,dotted] (x)--(x2);
\draw[be,dotted] (y)--(y2);
\draw[ce] (x) to[bend left=10] (y) (x) to[bend right=10] (y);
\draw[ce] (x2) to[bend left=10] (y2) (x2) to[bend right=10] (y2);
\draw[ce] (x)--(y2) (x2)--(y);
\node[text=cred] at (2.5,1.45) {\(P_w\)};
\node[text=cblue] at (2.5,-1.45) {\(Q_w\)};
\node at (1.7,-2.3) {(a) the star \(\sigma\)};
\end{scope}
\begin{scope}[xshift=72mm]
\node[rv,label=left:\(w\)] (w) at (0,0) {};
\node[bv,label=above:\(x\)] (x) at (1.6,1.1) {};
\node[rv,label=above:\(x'\)] (x2) at (3.4,1.1) {};
\node[rv,label=below:\(y\)] (y) at (1.6,-1.1) {};
\node[bv,label=below:\(y'\)] (y2) at (3.4,-1.1) {};
\draw[re] (w)--(x2) (w)--(y) (x2)--(y);
\draw[be] (x)--(y2);
\draw[ce] (w)--(x) (w)--(y2);
\draw[ce,dotted] (x)--(x2) (y)--(y2);
\draw[ce] (x) to[bend left=10] (y) (x) to[bend right=10] (y);
\draw[ce] (x2) to[bend left=10] (y2) (x2) to[bend right=10] (y2);
\node at (1.7,-2.3) {(b) the star \(\sigma^{xy}\)};
\end{scope}
\end{tikzpicture}

\caption{The two ends left in place. Dotted segments stand for paths of unknown length. After the exchange \(x'\) already has two red neighbours, \(w\) and \(y\). A pivot at \(v,w\) gives the corresponding test at \(y'\).}\label{fig:typeB}
\end{figure}

\section{Removing the parity assumption}\label{sec:finish}

To make all degrees odd, we shall add edges. Any good bisection of the enlarged graph works in the original graph. But what if adding the edges creates one of the six exceptions? It turns out that deleting even one edge restores the freedom to balance the colours.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:delete}
Deleting any edge of \(F_j\) leaves a graph with a pseudoforest bisection.
\end{lemma}
\begin{proof}
Let \(e\) be the deleted edge and let \(L\) be the piece containing an end of \(e\). Colour \(v\) red. Give \(L\) and one other piece a red majority of one, and the remaining three pieces a blue majority of one. This gives balance. Use the colourings of Figure~\ref{fig:pieces} on the four intact pieces, reversing colours as required. They attach just one red cycle to \(v\). It suffices to keep any red cycle of \(L\) separate from \(v\).

If \(e=vw\), the piece is detached and we use the usual colouring. For an internal edge, recall the pairs in the definition of the two types.
\begin{itemize}
\item If \(e\) is not within a pair, choose \(w\) and one member of each pair red so as to include both ends of \(e\). Deleting \(e\) breaks the red cycle.
\item If \(e\) lies within a pair, choose both ends red and one member of each other pair red. The remaining red edges form a digon or a triangle. The root \(w\) is blue, so this cycle is separate from \(v\).
\end{itemize}
The blue minority in \(L\) is a tree in every case.
\end{proof}

\Needspace{10\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~1 showed that each \(F_j\) fails. Proposition~\ref{prop:necessity} proves the converse for odd degrees.

Suppose \(G\) has even order and has vertices of even degree. There are an even number of such vertices by the handshaking lemma. Pair them and add an edge within each pair, allowing parallel edges. The resulting connected graph has all degrees odd and at most five. If it is exceptional, delete one of the added edges and use Lemma~\ref{lem:delete}. Otherwise apply Proposition~\ref{prop:necessity}. In either case the bisection survives deletion of all remaining added edges.

If \(G\) has odd order, attach a new leaf at a vertex of even degree. This gives a graph of even order and maximum degree at most five. Its leaf excludes all six exceptions. Removing it from a good bisection leaves two pseudoforests whose orders differ by one.
\end{proof}

\Needspace{13\baselineskip}
\section{Maximum bisections can fail}\label{sec:max}

Could we have minimised the cost directly among bisections? This would give a \emph{maximum bisection}, one with the most crossing edges. Da Silva~\cite[Appendix~A, p.~56, Figures~A.1 and~A.2]{thesis} found two maximum bisections of one 5-regular graph, only one of them a pseudoforest bisection. She asked whether ties could always be resolved in favour of a pseudoforest bisection.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:max}
There is a simple 5-edge-connected 5-regular graph of order \(28\) with a unique maximum bisection up to interchanging the classes. This bisection has \(60\) crossing edges and is not a pseudoforest bisection, whereas the largest pseudoforest bisection has \(58\) crossing edges.
\end{theorem}

\subsection*{The construction}

Start with the smallest simple graph that fails to be a pseudoforest, a \(K_4\) minus an edge. Put it in one class and five disjoint edges in the other, since the classes must span equally many edges in a regular graph. How can we make every exchange that breaks up the obstruction lose crossing edges?

Index the five disjoint edges \(M_i\) by the vertices of an auxiliary \(K_5\). For each edge \(ij\) introduce a vertex \(x_{ij}\) adjacent to both ends of \(M_i\) and both ends of \(M_j\). The ten vertices \(x_{ij}\) still need one edge each, and the obstruction needs ten in total. Four more vertices can receive these twenty edges. This gives the four parts in Figure~\ref{fig:blocks},
\begin{gather*}
 H=\{h_1,h_2,h_3,h_4\},\qquad Z=\{z_1,z_2,z_3,z_4\},\\
 X=\{x_{ij}:1\le i<j\le5\},\qquad M=M_1\cup\cdots\cup M_5,
\end{gather*}
where we identify \(M_i\) with its pair of ends. Set \(V_1=H\cup X\) and \(V_2=Z\cup M\).
\begin{itemize}
\item The internal edges are those of \(K_4-h_3h_4\) on \(H\) and the five pairs in \(M\).
\item In \(Z\), the neighbours of \(h_1,h_2,h_3,h_4\) are respectively
\(\{z_1,z_2\}\), \(\{z_3,z_4\}\), \(\{z_1,z_2,z_3\}\) and \(\{z_1,z_2,z_4\}\).
\item Besides its four neighbours in \(M\), each \(x_{ij}\) has one neighbour in \(Z\). In lexicographic order of \(ij\) we choose \(z_1,z_1,\ z_2,z_2,\ z_3,z_3,z_3,\ z_4,z_4,z_4\).
\end{itemize}
The graph is simple and 5-regular, and \(5\cdot14-2\cdot5=60\) edges cross the bisection.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\node[blk] (H) at (0,2.3) {\(H\)\enspace four vertices\\ \(K_4\) minus an edge};
\node[blk] (X) at (0,0) {\(X\)\enspace ten vertices \(x_{ij}\)\\ no edges inside};
\node[blk] (Z) at (7.4,2.3) {\(Z\)\enspace four vertices\\ no edges inside};
\node[blk] (M) at (7.4,0) {\(M\)\enspace five pairs \(M_i\)\\ one edge in each pair};
\draw[line width=1.4pt] (H)--node[above]{\(10\) edges}(Z);
\draw[line width=1.4pt] (X)--node[above,sloped]{\(10\) edges}(Z);
\draw[line width=3.2pt] (X)--node[below]{\(40\) edges}(M);
\node at (0,3.35) {class \(V_1\)};
\node at (7.4,3.35) {class \(V_2\)};
\end{tikzpicture}
\caption{The graph of Theorem~\ref{thm:max}. All \(60\) edges between the four parts cross the bisection \((V_1,V_2)\). The five edges inside \(H\) make \(V_1\) fail to be a pseudoforest.}\label{fig:blocks}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:max}]
\emph{Edge connectivity.} Consider a nontrivial cut. If it splits a pair \(M_i\), it contains the edge of the pair and one edge at each of the four common neighbours of its members. If the five pairs stay intact but lie on both sides, at least four index pairs \(i,j\) have \(M_i,M_j\) on opposite sides. Each such \(x_{ij}\) contributes two crossing edges.

We may therefore suppose that all of \(M\) lies on one side. Each vertex of \(X\) on the other side contributes four edges to the cut. Two such vertices suffice. If there is exactly one, the connected graph on \(H\cup Z\cup X\) contributes at least one further edge.

It remains to consider a nonempty side contained in \(H\cup Z\). If its order \(l\) is at most five, simplicity gives at least \(5l-l(l-1)=l(6-l)\ge5\) edges leaving it. A larger side contains at least two vertices of \(Z\). Three suffice, since each sends at least two edges to \(X\). With exactly two, the side contains all of \(H\), so in addition to the four or more edges to \(X\) there are edges to the other two vertices of \(Z\).

\emph{What must an exchange cost?} A class \(A\) of order \(14\) gives \(70-2e(A)\) crossing edges. We must show \(e(A)>5\) unless \(A=V_1\) or \(V_2\).

Write \(A=(V_1\setminus S)\cup T\) with \(S\subseteq V_1\), \(T\subseteq V_2\) and \(|S|=|T|=r\). Taking the complement if necessary, we may suppose \(1\le r\le7\). Let \(i_1\) count edges inside \(V_1\) meeting \(S\), and \(i_2\) edges inside \(V_2\) meeting \(T\). We lose \(i_1\) edges and gain \(e(T)+e(T,V_1\setminus S)\). Summing degrees in \(T\) gives
\begin{equation}\label{eq:gain}
 e(A)-e(V_1)=5r-i_1-i_2-e(S,T).
\end{equation}

\Needspace{10\baselineskip}
\emph{Splitting the count.} Write \(S_H=S\cap H\) and similarly \(S_X,T_Z,T_M\), with sizes \(h,s,z,p\), respectively. Each \(x_{ij}\in S_X\) sends at most one edge to \(T_Z\) and at most two to \(T_M\) unless a whole pair moves. Allow three edges per vertex of \(S\), leaving two per vertex of \(T\). Grouping by the three links in Figure~\ref{fig:blocks} gives

\[
 5r=3(h+s)+2(z+p)
 =\underbrace{(3h+2z)}_{H\text{ and } Z}
  +\underbrace{s}_{X\text{ and } Z}
  +\underbrace{(2s+2p)}_{X\text{ and } M}.
\]
We shall include the edges counted by \(i_1\) in the first bound and those counted by \(i_2\) in the last.

\emph{The four vertices of \(H\).} We claim that
\begin{equation}\label{eq:diamond}
 i_1+e(S_H,T_Z)\le 3h+2z,\qquad\text{strictly if }z>0.
\end{equation}
For \(h\le1\) use \(i_1\le3h\) and \(e(S_H,T_Z)\le z\). For \(h=2\) use \(i_1\le5<6\) and \(e(S_H,T_Z)\le2z\). For \(h\ge3\), only \(z_1,z_2\) have more than two neighbours in \(H\), and each has three. Thus the left side is at most \(5+2z+2<3h+2z\).

\emph{The five pairs in \(M\).} Of the \(d\) pairs meeting \(T\), call a pair \emph{full} if both members belong to \(T\). Let \(a\) count the full pairs. Then \(i_2=d\) and \(p=d+a\). Count up to two edges to \(T_M\) at each \(x_{ij}\in S_X\). When can there be more?

A third edge requires one of \(M_i,M_j\) to lie entirely in \(T\) and the other to meet \(T\). A fourth requires both to lie entirely in \(T\). Thus we count each extra edge by choosing a full pair and a different pair meeting \(T\). Two full pairs give two orders, exactly as required. Over all ten vertices \(x_{ij}\) there are at most \(a(d-1)\) extra edges, so
\begin{equation}\label{eq:pair}
 i_2+e(S_X,T_M)\le d+2s+a(d-1)\le 2s+2p .
\end{equation}
The last inequality reduces to \(a(d-3)\le d\). For \(d\le4\) this follows from \(a\le d\). For \(d=5\) we have \(a=p-5\le r-5\le2\).

\emph{Where strictness enters.} Summing the three bounds gives \(i_1+i_2+e(S,T)\le5r\). If \(z>0\), \eqref{eq:diamond} is strict. If \(z=0\) and \(s>0\), the middle bound is strict since \(e(S_X,T_Z)=0\). Finally, if \(s=z=0\), we exchange vertices of \(H\) with vertices of \(M\). No edges join these parts, and \(i_1+i_2\le3r+r<5r\). Thus \eqref{eq:gain} is positive in every case. This proves uniqueness up to interchanging the classes, and every other bisection has at most \(58\) crossing edges.

\emph{A pseudoforest bisection with \(58\) crossing edges.} Exchange \(h_2\) with \(z_3\). In the first class the remaining edges of \(H\) form a path on \(h_1,h_3,h_4\). The new vertex \(z_3\) is joined to \(h_3\) and to three vertices of \(X\). In the second class the only edges are the five pair edges and the edge \(h_2z_4\). Each class is a forest with six edges, so \(58\) edges cross.
\end{proof}

\Needspace{12\baselineskip}
\section{Cut violations and matchings}\label{sec:flow}

There is one more question about the exchange at the end of Section~\ref{sec:max}. Does the bisection with 58 crossing edges actually give a three-flow?

First consider a 5-regular graph on \(2k\) vertices. If one class has \(t\) tree components and total positive excess \(D\), it spans \(k-t+D\) edges. The cut therefore has size
\[
 5k-2(k-t+D)=3k+2(t-D).
\]
In a pseudoforest bisection \(D=0\) on both sides, so the two classes have the same number of trees. Every extra pair of trees adds two crossing edges and gives us one more pair to match. In the 58-edge bisection we have to match eight trees on each side.

Tutte's conjecture asks for a nowhere-zero three-flow in every 4-edge-connected graph. By Kochol~\cite{Kochol,KH} it suffices to consider simple 5-connected Hamiltonian 5-regular graphs. For 5-regular graphs da Silva and Dahab~\cite[Theorems~1 and~2]{SD} characterised the bisections giving a three-flow by a matching test and by cut inequalities. See also Jaeger's balanced valuations~\cite{Jaeger} and the formulation with transversals in Ahanjideh and Kov\'acs~\cite[Lemma~3.2]{AK}. We ask how badly a fixed bisection can violate the cut inequalities, even when its classes fail to be pseudoforests.

\subsection{The two contributions to a violation}
We allow degrees three and five in this section. Write a bisection as \((\Vp,\Vm)\), with \(k\) vertices in each class, and set \(s_x=1\) on \(\Vp\) and \(s_x=-1\) on \(\Vm\). For \(S\subseteq V(G)\) let \(s(S)=\sum_{x\in S}s_x\). Write \(\delta(S)\) for the set of edges with just one end in \(S\) and \(\bd(S)=|\delta(S)|\). An orientation with outdegree minus indegree \(3s_x\) at each \(x\) requires \(3s(S)\le\bd(S)\) for every \(S\). Since the difference is even, it is convenient to take half the largest violation,
\[
 \gamma=\max_{S\subseteq V(G)}\frac{3s(S)-\bd(S)}2.
\]
The empty set gives zero, so \(\gamma\) is a nonnegative integer. Taking complements shows that interchanging the classes preserves \(\gamma\).

In the positive class, each vertex of degree five needs one incoming edge and a vertex of degree three needs none. The negative class has the corresponding requirements for outgoing edges. Thus the number of internal edges a component \(C\) can accommodate is at most the number \(n_5(C)\) of its vertices of degree five in \(G\). For any vertex set \(L\) put
\[
 f(L)=e(L)-n_5(L),\qquad
 D_*(L)=\sum_{C\ \mathrm{component\ of}\ G[L]}\max\{f(C),0\}.
\]
For 5-regular graphs \(D_*=D\). In general \(D_*(L)=0\) permits trees with at most one vertex of degree three and unicyclic components with none.

A component has \(f(C)<0\) precisely when it is a tree whose vertices all have degree five in \(G\), and then \(f(C)=-1\). These are the trees that need one edge from outside the class. Let \(\TT_+\) and \(\TT_-\) be the two families of such trees, including isolated vertices of degree five. Form the bipartite graph \(J\) on these families by joining trees linked by at least one edge of \(G\). Write \(t_\pm=|\TT_\pm|\) and let \(\nu\) be the maximum size of a matching in \(J\) (Figure~\ref{fig:J}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,cmp/.style={draw,circle,inner sep=1pt,minimum size=8mm},oth/.style={draw,rounded corners=2pt,inner sep=4pt}]
\node[cmp] (a1) at (0,1.8) {\(T_1\)};
\node[cmp] (a2) at (2.2,1.8) {\(T_2\)};
\node[cmp] (a3) at (4.4,1.8) {\(T_3\)};
\node[oth] (ao) at (7.2,1.8) {other components};
\node[cmp] (b1) at (0,0) {\(T'_1\)};
\node[cmp] (b2) at (2.2,0) {\(T'_2\)};
\node[cmp] (b3) at (4.4,0) {\(T'_3\)};
\node[oth] (bo) at (7.2,0) {other components};
\draw[line width=2pt] (a1)--(b1) (a2)--(b3);
\draw (a1)--(b2) (a3)--(b3);
\node[left] at (-.7,1.8) {\(\TT_{+}\)};
\node[left] at (-.7,0) {\(\TT_{-}\)};
\end{tikzpicture}
\caption{An example of the graph \(J\). Its vertices are the tree components without vertices of degree three. Here both families have \(t=3\) trees and a largest matching, drawn thick, has \(\nu=2\) edges. The two trees \(T'_1,T'_2\) have only one neighbour \(T_1\). If both excesses vanish, Proposition~\ref{prop:gamma} gives \(\gamma=t-\nu=1\).}\label{fig:J}
\end{figure}

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:gamma}
For every bisection of a graph with degrees in \(\{3,5\}\),
\begin{equation}\label{eq:gamma}
 \gamma=D_*(\Vp)+t_- -\nu=D_*(\Vm)+t_+ -\nu.
\end{equation}
In particular, when both excesses vanish, \(t_+=t_-=t\) and \(\gamma=t-\nu\).
\end{proposition}

\Needspace{11\baselineskip}
\begin{proof}
Describe a cut by the positive vertices on its first side and the negative vertices on its second. For a shore \(S\), these sets are
\[
 A=S\cap\Vp,\qquad C=\Vm\setminus S.
\]
We have \(2f(L)=3|L|-\bd(L)\) by the degree sum. Also \(s(S)=|A|+|C|-k\), and counting the edges of the cut gives
\[
 \bd(S)=\bd(A)+\bd(C)-\bd(\Vm)+2e(\Vp\setminus A,\Vm\setminus C).
\]
Indeed, for an edge between classes the first three terms on the right give the correct contribution unless neither end is in \(A\cup C\), in which case they give \(-1\) instead of \(1\). Thus
\begin{equation}\label{eq:symmetric}
 \frac{3s(S)-\bd(S)}2
 =f(A)+f(C)-f(\Vm)-e(\Vp\setminus A,\Vm\setminus C).
\end{equation}

We maximise over \(A\) and \(C\) independently of any size constraint. Whenever \(A\) meets a component of \(G[\Vp]\), we may enlarge \(A\) to include it all. Each adjacent vertex adds at least one edge and at most one to \(n_5(A)\), and the last term can only improve. The same applies to \(C\). We may also include every component with \(f\ge0\).

All remaining choices concern the trees in \(J\). Including a tree costs one unit. Leaving two adjacent trees out costs at least one unit in the last term of \eqref{eq:symmetric}, one for each edge between them in \(G\). Whenever an edge of \(J\) has both ends omitted, we may therefore include one endpoint without decreasing the expression. Hence there is an optimum in which the included trees form a vertex cover of \(J\).

By K\H{o}nig's theorem the smallest such cover has size \(\nu\). The maximum in \eqref{eq:symmetric} is consequently
\[
 D_*(\Vp)+D_*(\Vm)-f(\Vm)-\nu
 =D_*(\Vp)+t_- -\nu,
\]
since \(f(\Vm)=D_*(\Vm)-t_-\). Interchanging the classes gives the other expression.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}\label{cor:flow}
A bisection of a graph with degrees in \(\{3,5\}\) admits an orientation of imbalances \(3s_x\) if and only if \(D_*(\Vp)=D_*(\Vm)=0\) and \(J\) has a perfect matching. Such a graph has a nowhere-zero integer three-flow if and only if some bisection meets these conditions.
\end{corollary}
\begin{proof}
An orientation as above forces \(\gamma=0\). Since \(\nu\le\min\{t_+,t_-\}\), both excesses in \eqref{eq:gamma} must vanish and \(t_+=t_-=\nu\). Conversely, choose one representative edge of \(G\) for each edge of a perfect matching. Orient all edges between classes from \(\Vp\) to \(\Vm\) except the representatives, which go the other way.

In \(\Vp\), root each tree at its vertex of degree three if present, and otherwise at the end of its representative. Direct tree edges away from the root. In each unicyclic component direct the cycle cyclically and the remaining edges away from it. Every vertex of degree five now has one incoming edge, and every vertex of degree three has none. Reverse these rules in \(\Vm\).

This orientation gives a nowhere-zero flow modulo three by assigning value one to every arc. Conversely, a nowhere-zero flow modulo three gives an orientation with all imbalances divisible by three, hence equal to \(3\) or \(-3\) by degree and parity. Their sum is zero. The last assertion follows from the equivalence of modular and integer flows~\cite{Tutte}.
\end{proof}

If both excesses vanish but the matching has deficiency \(h=t-\nu>0\), the same construction with a maximum matching and arbitrary roots on the unmatched trees gives imbalance \(5s_x\) at just those \(2h\) roots and \(3s_x\) elsewhere. For graphs with vertices of degree three, Theorem~\ref{thm:main} alone need not make \(D_*\) vanish. Even a tree contributes to \(D_*\) if it contains two vertices of degree three.

\subsection{The two bisections on 28 vertices}
Return to Theorem~\ref{thm:max} and take \(V_1\) as the positive class. In the maximum bisection \(H\) has excess one, and all nine negative trees can be matched. Each column below gives one pair of a matching.
\[
 \begin{array}{ccccccccc}
 z_1&z_2&z_3&z_4&M_1&M_2&M_3&M_4&M_5\\
 x_{13}&x_{14}&x_{23}&x_{45}&x_{15}&x_{12}&x_{34}&x_{24}&x_{35}.
 \end{array}
\]
Here a singleton tree is denoted by its vertex. Thus \(\gamma=1\), witnessed by \(H\) itself, since \(3s(H)-\bd(H)=12-10\).

After exchanging \(h_2\) and \(z_3\), match the tree containing \(h_1\) to the tree \(h_2z_4\) using \(h_1h_2\). The remaining seven pairs are
\[
 \begin{array}{ccccccc}
 z_1&z_2&M_1&M_2&M_3&M_4&M_5\\
 x_{13}&x_{14}&x_{15}&x_{12}&x_{34}&x_{45}&x_{35}.
 \end{array}
\]
This answers the question at the start of the section. Giving up two crossing edges yields a bisection that certifies a three-flow.

\subsection{Disjoint witnesses and the orders of the trees}
Suppose now that both excesses vanish. A violation comes entirely from the failure of Hall's condition~\cite{Hall}. A violating shore and its complement already give opposite signs. What matters here is that each witness can be confined to a family of trees and its neighbouring components. Da Silva and Dahab~\cite[pp.~91--92]{SD} use such a family in the 5-regular case. By choosing the two families together we can count how many vertices they occupy.

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:orders}
Let \(G\) be \(\lambda\)-edge-connected, \(\lambda\ge1\), with degrees in \(\{3,5\}\), and suppose \(D_*(\Vp)=D_*(\Vm)=0\). If \(h=t-\nu>0\), there are disjoint sets \(X,Y\), each meeting both classes, such that
\begin{equation}\label{eq:two}
 3s(X)-\bd(X)=-3s(Y)-\bd(Y)=2h .
\end{equation}
If \(n_1\le\cdots\le n_{2t}\) are the orders of the trees in \(\TT_+\cup\TT_-\), these sets can be chosen with
\begin{equation}\label{eq:sorted}
 \lambda+2h\ \le\ 3s(X)\ \le\ 3\left(k-\sum_{i=1}^{t+h}n_i\right).
\end{equation}
\end{proposition}
\begin{proof}
Let \(\KK\) be a minimum vertex cover of \(J\) and put \(\IIp=\TT_+\setminus\KK\), \(\IIm=\TT_-\setminus\KK\). Together these families contain \(2t-\nu=t+h\) trees, at least \(h\) on each side. No edge joins them. Write \(W_+,W_-\) for their respective vertex unions in \(G\).

By the proof of Proposition~\ref{prop:gamma}, \(S=(\Vp\setminus W_+)\cup W_-\) attains the maximum in \eqref{eq:symmetric}. Its complement attains the opposite maximum. We can localise both. Let \(X\) consist of \(W_-\) and all positive components adjacent to it. Each positive tree of \(\KK\) has a neighbour in \(\IIm\), since otherwise we could remove that tree from the cover. Thus the components discarded from \(S\) have \(f=0\) and no edge to \(W_-\). By \eqref{eq:symmetric} the value is unchanged. Obtain \(Y\) from the complement in the same way with signs reversed. Each set meets both classes because each tree in either family has edges to the opposite class. This proves \eqref{eq:two}.

Finally, shrinking \(S\) to \(X\) removed only positive vertices. Hence
\[
 s(X)\le s(S)=k-|W_+|-|W_-|\le k-\sum_{i=1}^{t+h}n_i.
\]
Since \(\bd(X)\ge\lambda\), this gives \eqref{eq:sorted}.
\end{proof}

In particular, for \(t>0\) a perfect matching is guaranteed whenever
\[
 3\left(k-\sum_{i=1}^{t+1}n_i\right)<\lambda+2.
\]
For example, in a 5-edge-connected 5-regular graph with all monochromatic trees of order \(a\), it suffices that each class have at most \(a+2\) vertices in unicyclic components. If \(t=0\) the matching is already perfect.

\section{How close can a deficient bisection come?}\label{sec:example}

For a pseudoforest bisection of a connected 5-regular graph, put
\[
 \eta=\max_{\varnothing\ne S\subsetneq V(G)}\frac{|s(S)|}{\bd(S)}.
\]
By Proposition~\ref{prop:gamma} and Corollary~\ref{cor:flow} the bisection gives a three-flow exactly when \(\eta\le1/3\). Suppose instead that its matching is deficient. The smallest possible additive violation is two, but the effect of those two units on the ratio depends on the size of the cut. How close to \(1/3\) can we come on \(2k\) vertices?

\Needspace{6\baselineskip}
\begin{proposition}\label{prop:ratio}
For every deficient pseudoforest bisection of a connected 5-regular graph of order \(2k\),
\begin{equation}\label{eq:ratio}
 \eta\ge\frac{k-2}{3k-8}.
\end{equation}
Equality requires that each class have just one tree component, a single vertex, and that the two singletons be nonadjacent.
\end{proposition}
\begin{proof}
Take \(X\) from Proposition~\ref{prop:orders}. Its imbalance \(a=s(X)\) satisfies
\[
 0<a\le k-\sum_{i=1}^{t+h}n_i\le k-t-h\le k-2 .
\]
Since \(\bd(X)=3a-2h>0\), we have
\[
 \eta\ge\frac{a}{3a-2h}\ge\frac{a}{3a-2}\ge\frac{k-2}{3k-8}.
\]
The last fraction is obtained by taking the largest possible \(a\), since \(a/(3a-2)\) is strictly decreasing for \(a\ge1\). Equality forces \(a=k-2\), so \(t=h=1\) and \(n_1=n_2=1\). The singletons are nonadjacent because \(\nu=0\).
\end{proof}

\subsection{Why two cycles suffice}
Guided by the equality case, take singletons \(p,q\) of opposite signs. Put the other positive vertices on one cycle and the other negative vertices on another. This choice forces equality regardless of how the edges between classes are arranged, provided \(pq\) is absent.

Indeed, write \(\Vp=X\cup\{p\}\), \(\Vm=Y\cup\{q\}\), where \(X,Y\) induce cycles of order \(n=k-1\) and \(p,q\) are isolated within their classes. Since \(q\) has all five neighbours in \(X\), the set \(S_0=X\cup\{q\}\) has
\begin{equation}\label{eq:only}
 s(S_0)=n-1,\qquad \bd(S_0)=3n-5,\qquad 3s(S_0)-\bd(S_0)=2.
\end{equation}
Only the edges from \(X\) to \(Y\) leave this set (Figure~\ref{fig:badcut}).

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[font=\small]
\filldraw[rounded corners=5pt,fill=black!3,draw=black!53] (-1.22,-.62) rectangle (1.22,3.01);
\node[anchor=east] at (-1.53,2.1) {\(\Vp\)};
\node[anchor=east] at (-1.53,.27) {\(\Vm\)};
\node[anchor=east] at (-1.53,1.18) {\(S_0\)};
\draw[black!55] (-1.49,1.18)--(-1.22,1.18);
\draw[ce,line width=.9pt] (0,1.55)--node[right]{\(5\)} (0,.27);
\draw[ce,line width=.9pt] (5.2,2.1)--node[right]{\(5\)} (5.2,.82);
\draw[ce,line width=2pt] (.53,1.91)--node[fill=white,inner sep=3pt,sloped,above=1pt]{\(3n-5\) edges} (4.67,.46);
\draw[re,line width=.7pt] (0,2.1) circle (.56);
\draw[be,line width=.7pt] (5.2,.27) circle (.56);
\foreach \a in {0,18,...,342}{
 \node[rv,inner sep=.94pt] at ($(0,2.1)+(\a:.56)$) {};
 \node[bv,inner sep=1.01pt,line width=.6pt] at ($(5.2,.27)+(\a:.56)$) {};
}
\node at (0,2.1) {\(X\)};
\node at (5.2,.27) {\(Y\)};
\node[rv,label=above:\(p\)] at (5.2,2.1) {};
\node[bv,label=below:\(q\)] at (0,.27) {};
\end{tikzpicture}
\caption{Rows give the bisection. The shaded column gives the violating shore \(S_0\). Each grey line represents the indicated number of edges.}\label{fig:badcut}
\end{figure}

\Needspace{10\baselineskip}
In fact \(S_0\) is the \emph{only} set with \(3s(S)>\bd(S)\). For \(A=S\cap\Vp\), \(C=\Vm\setminus S\), identity~\eqref{eq:symmetric} reads
\[
 \frac{3s(S)-\bd(S)}2
 =1-\bigl(|A|-e(A)\bigr)-\bigl(|C|-e(C)\bigr)-e(\Vp\setminus A,\Vm\setminus C).
\]
All three subtracted quantities are nonnegative integers. For a violation they must all vanish. Thus \(A\) is empty or all of \(X\), and \(C\) is empty or all of \(Y\). In particular \(p\notin A\) and \(q\notin C\). The last term then forces all neighbours of \(q\) into \(A\) and all neighbours of \(p\) into \(C\). This gives \(A=X\), \(C=Y\) and \(S=S_0\). Taking complements handles negative imbalance, proving equality in \eqref{eq:ratio}.

\subsection{Sharpness under high connectivity}
It remains to arrange the crossing edges. We do this so that the failure of the matching test persists even in the class of graphs singled out by Kochol's reduction. For an earlier example of a bisection failing the test see da Silva and Dahab~\cite[Figure~3]{SD}.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:family}
For every \(n\ge20\) with \(4\mid n\) and \(3\nmid n\), there is a simple 5-connected Hamiltonian 5-regular graph of order \(2n+2\) and girth five in which every cut with at least two vertices on each side has size at least eight. It has a pseudoforest bisection of deficiency one with
\[
 \eta=\frac{n-1}{3n-5}=\frac13+\frac{2}{3(3n-5)}.
\]
Exchanging two vertices gives a bisection of deficiency zero.
\end{theorem}

\begin{proof}
Take vertices \(x_i,y_i\) indexed modulo \(n\). Form \(X\) with the edges \(x_ix_{i+1}\) and \(Y\) with the edges \(y_iy_{i+3}\). Both are cycles since \(3\nmid n\). Join \(x_i\) to \(y_i,y_{i+5},y_{i+12}\) for all \(i\). This gives a simple 5-regular graph.

To insert the two singletons while preserving every old degree, mark exactly five indices
\[
 M=\{0,4,8,12,16\}
\]
and replace \(x_i y_i\) by \(x_iq\) and \(py_i\) for \(i\in M\). Thus \(p,q\) each have degree five and are nonadjacent. The bisection \(X\cup\{p\},Y\cup\{q\}\) has the required deficiency and ratio by the preceding argument.

The missing edge \(x_0y_0\) indicates a useful exchange. Removing \(x_0\) opens \(X\) into a path. The incoming \(y_0\) joins this path at \(x_{-5}\) and \(x_{-12}\), closing a single cycle, and \(p\) becomes a leaf at \(y_0\). Similarly \(x_0\) joins the path \(Y-y_0\) at \(y_5,y_{12}\), with \(q\) a leaf at \(x_0\). Neither class has a tree component left.

For a Hamiltonian cycle, cut \(X\) at \(x_0x_1,x_4x_5\) and join \(x_0\) to \(x_4\) through \(q\). Cut \(Y\) at \(y_4y_1,y_8y_5\) and join \(y_4\) to \(y_8\) through \(p\). On each cycle the two joined vertices are on different paths, since the two deleted edges are taken in the same cyclic direction. The resulting paths have ends \(x_1,x_5\) and \(y_1,y_5\). The edges \(x_1y_1,x_5y_5\) complete the Hamiltonian cycle.

The girth and connectivity verifications are given in Appendix~\ref{app:checks}.
\end{proof}

The first member has 42 vertices and attains \(19/55\). As \(n\) grows the ratios tend to \(1/3\). Thus for every \(\varepsilon>0\), the test \(\eta\le1/3+\varepsilon\) can accept a deficient bisection, even under the hypotheses of Theorem~\ref{thm:family}.

\Needspace{15\baselineskip}
\subsection*{A comparison with spanning trees}
Could one certify the bisection by choosing a distribution on spanning trees for which every imbalance is bounded by the expected number of tree edges in its cut? The same examples show the limitation of this test. In fact, all of them satisfy
\[
 |s(S)|\le \mathbb E\,|T\cap\delta(S)|\qquad(S\subseteq V(G)),
\]
for a suitable random spanning tree \(T\). To see this, give every edge weight \(\rho=(2n+1)/(5n+5)\). The weights sum to \(2n+1\), and for every nonempty proper \(S\), 5-edge-connectivity gives
\[
 \rho e(S)\le \tfrac52\rho(|S|-1)\le |S|-1 .
\]
The spanning tree polytope~\cite{Edmonds} therefore supplies a distribution with these edge probabilities. The expected cut size is \(\rho\bd(S)\), and \(\rho>(n-1)/(3n-5)\) for \(n\ge20\).

\Needspace{18\baselineskip}
\subsection*{Choosing a bisection}
The two examples separate the contributions in Proposition~\ref{prop:gamma}. Table~\ref{tab:twoexamples} uses \(D_\pm=D(V_\pm)\), taking \(V_1\) as positive in the first example.
\begin{table}[htb]
\centering\small
\begin{tabular}{@{}lccccc@{}}
\toprule
Bisection & Crossing edges & \((D_+,D_-)\) & \((t_+,t_-)\) & \(\nu\) & \(\gamma\)\\
\midrule
Theorem~\ref{thm:max}, maximum & 60 & \((1,0)\) & \((10,9)\) & 9 & 1\\
After \(h_2\leftrightarrow z_3\) & 58 & \((0,0)\) & \((8,8)\) & 8 & 0\\
\midrule
Theorem~\ref{thm:family}, \(n=20\) & 65 & \((0,0)\) & \((1,1)\) & 0 & 1\\
After \(x_0\leftrightarrow y_0\) & 63 & \((0,0)\) & \((0,0)\) & 0 & 0\\
\bottomrule
\end{tabular}
\vspace{3pt}
\caption{Two exchanges, each giving up two crossing edges.}\label{tab:twoexamples}
\end{table}

On 28 vertices the exchange removes the excess of a component. On 42 vertices it eliminates two unmatched trees. In both graphs a single exchange gives a three-flow. For the graphs in Conjecture~\ref{conj:kamak}, Theorem~\ref{thm:main} always supplies a bisection with both excesses zero. Can one choose such a bisection so that the trees on opposite sides can also be perfectly matched? By Corollary~\ref{cor:flow} and Kochol's reduction, this is precisely the remaining question for Tutte's three-flow conjecture.

\Needspace{18\baselineskip}
\appendix
\section{Girth and connectivity of the sharp examples}\label{app:checks}

Why choose offsets \(0,5,12\) in Theorem~\ref{thm:family}? Their differences exclude short cycles. The two matchings of offsets \(5\) and \(12\) survive the insertion of \(p,q\). A cut meeting few of their edges would have to change very little under a shift by \(12-5=7\), a condition we will use on both cycles.

\subsection*{Girth}
First omit \(p,q\). The six ordered differences of distinct offsets are the residues \(\pm5,\pm7,\pm12\). They are distinct modulo \(n\) for the allowed orders (\(n=20\) or \(n\ge28\)). An alternating four-cycle would repeat a difference. A triangle or a four-cycle using just two edges between \(X\) and \(Y\) would require a difference of offsets equal to the displacement along one or two cycle edges. The possibilities are \(\pm1,\pm2\) on \(X\), \(\pm3,\pm6\) on \(Y\), and \(\pm2,\pm4\) for one step on each. None is an offset difference.

Since \(4\mid n\), the marked vertices are at least four steps apart on each cycle. Two marked vertices of the same cycle cannot have a common neighbour across the cycles. Their indices agree modulo four, so this would require offsets \(0,12\), and the edge of offset zero at a marked vertex was removed. Thus no triangle or four-cycle uses \(p\) or \(q\) alone. They are nonadjacent with no common neighbour, so none uses both. Finally \(x_2x_1x_0y_5y_2x_2\) is a pentagon.

\subsection*{Edge cuts}
Suppose a cut of size at most seven has at least two vertices on each side. In fact each side has at least six vertices. In a simple graph of girth five a set of two to four vertices induces a forest, and a set of five spans at most five edges. In a 5-regular graph each such set therefore has boundary at least eight.

Let \(A,B\) be the sets of indices from \(X,Y\) on one side of the cut. The two intact matchings contribute
\begin{equation}\label{eq:shifts}
 d=|(A+5)\triangle B|+|(A+12)\triangle B|
 \ \ge\ 2\bigl|\,|A|-|B|\,\bigr|
\end{equation}
cut edges, where \(\triangle\) is symmetric difference. If one cycle lies entirely on one side, the other side has at most three vertices of the other cycle by \eqref{eq:shifts}, hence at most five vertices in all.

Thus the cut splits both cycles and contains at least four cycle edges. Hence \(d\le3\). At least one cycle contributes exactly two cut edges, so its vertices on either side form an interval in cyclic order. Let \(I\) be the index set of the shorter interval, of order \(a\le n/2\). By the triangle inequality for symmetric difference,
\[
 d\ge |I\triangle(I+7)|.
\]
For an interval on \(X\) compare \(A+5\) with \(A+12\). For one on \(Y\) compare \(B-5\) with \(B-12\), taking the corresponding side in \eqref{eq:shifts}.

A shift of seven indices moves a vertex a cyclic distance \(r\ge2\) on either cycle, since \(7\not\equiv 0,\pm1,\pm3\pmod n\). Shifting an interval of order \(a\le n/2\) by this distance loses \(\min(a,r)\) vertices and gains just as many. Hence \(2\min(a,r)\le3\), forcing \(a=1\). The same side contains at most two vertices of the other cycle by \eqref{eq:shifts}, and hence at most five vertices, a contradiction.

\Needspace{19\baselineskip}
\subsection*{Vertex connectivity}
Delete at most four vertices. If either cycle loses at most one vertex, what remains of it is connected. Every surviving vertex of the other cycle has two distinct neighbours on the first via the intact matchings, at least one of which survives. Each surviving special vertex also retains a neighbour. Disconnection therefore requires exactly two deletions from each cycle.

In that case every remaining component meets both cycles. An unmarked vertex has three neighbours on the other cycle, so at least one survives. Each surviving marked vertex of \(X\) is joined through \(q\) to at least two other surviving marked vertices of \(X\). Their neighbour sets in \(Y\) are pairwise disjoint by the girth bound, so two deletions cannot block all their edges to \(Y\). The same holds on \(Y\) using \(p\).

If the graph is disconnected, it consequently has exactly two components, each containing one surviving path of each cycle. Let the shorter path in \(X\) start at \(x_i\) in direction \(+1\) and have \(a\le(n-2)/2\) vertices. Its deleted boundary vertices are \(x_{i-1}\) and \(x_{i+a}\). For each of the first \(\min(3,a)\) indices \(j\) on the path, \(x_{j-7}\) survives on the other path. Indeed its offset from \(i\) lies between \(n-7\) and \(n-5\), strictly between \(a\) and \(n-1\). The two vertices \(x_j,x_{j-7}\) share the neighbour \(y_{j+5}\), so that neighbour must have been deleted. There are only two deletions in \(Y\), whence \(a\le2\).

Now take a surviving \(y_t\) in the component of the short path. Both \(x_{t-5}\) and \(x_{t-12}\) must lie on this path or among its two deleted boundary vertices. This would put two indices seven apart in an interval of at most four consecutive indices, which is impossible.

\section*{AI disclosure}
The author used Astra 6.3 to assist in preparing the manuscript. The author has verified all results, proofs and references and takes full responsibility for the content of the paper.

\Needspace{33\baselineskip}


\begin{thebibliography}{99}
\bibitem{AK} M. Ahanjideh and I. Kov\'acs,
\emph{Nowhere-zero 3-flows in Cayley graphs on solvable groups of twice square-free order},
\arxiv{2603.24175} (2026).

\bibitem{thesis} C. Nunes da Silva,
\href{https://www.servidores.ufscar.br/candida/publications/msc-thesis.pdf}{\emph{A conjetura dos 3-fluxos de Tutte e emparelhamentos em grafos bipartidos}},
Master's thesis, Instituto de Computa\c c\~ao, Universidade Estadual de Campinas, Campinas, 2001.

\bibitem{short} C. Nunes da Silva and R. Dahab,
\emph{Tutte's 3-flow conjecture and matchings in bipartite graphs},
Electron. Notes Discrete Math. \textbf{7} (2001), 114--117.
\doi{10.1016/S1571-0653(04)00238-0}.

\bibitem{SD} C. Nunes da Silva and R. Dahab,
\href{https://combinatorialpress.com/ars-articles/volume-076-ars-articles/tuttes-3-flow-conjecture-and-matchings-in-bipartite-graphs/}{\emph{Tutte's 3-flow conjecture and matchings in bipartite graphs}},
Ars Combin. \textbf{76} (2005), 83--95.

\bibitem{Edmonds} J. Edmonds, \emph{Matroids and the greedy algorithm},
Math. Programming \textbf{1} (1971), 127--136.

\bibitem{EMT} L. Esperet, G. Mazzuoccolo and M. Tarsi,
\emph{Flows and bisections in cubic graphs},
J. Graph Theory \textbf{86} (2017), 149--158. \doi{10.1002/jgt.22118}.

\bibitem{Hall} P. Hall, \emph{On representatives of subsets},
J. London Math. Soc. \textbf{10} (1935), 26--30. \doi{10.1112/jlms/s1-10.37.26}.

\bibitem{HLM} R.-X. Hao, Y. Luo and E. M\'a\v cajov\'a,
\emph{2-quasi-bisections of subcubic graphs}, \arxiv{2612.10042v1} (2026).

\bibitem{IMS} D. Iarochkin, A. Mamleev, D. Shapko, A. Solganik and E. Yurov,
\emph{Bollob\'as--Scott bisections for maximum degree five},
\arxiv{2612.19394v1} (2026).

\bibitem{Jaeger} F. Jaeger, \emph{Balanced valuations and flows in multigraphs},
Proc. Amer. Math. Soc. \textbf{55} (1976), 237--242. \doi{10.1090/S0002-9939-1976-0427156-5}.

\bibitem{Kochol} M. Kochol, \emph{An equivalent version of the 3-flow conjecture},
J. Combin. Theory Ser. B \textbf{83} (2001), 258--261. \doi{10.1006/jctb.2001.2054}.

\bibitem{KH} M. Kochol,
\emph{Equivalences between hamiltonicity and flow conjectures, and the sublinear defect property},
Discrete Math. \textbf{254} (2002), 221--230. \doi{10.1016/S0012-365X(01)00372-7}.

\bibitem{Liu} M. Liu, \emph{Exact bisections of bridgeless cubic graphs},
\href{https://hexagonmath.org/2612.00887v1}{Hexagon 2612.00887v1} (2026).

\bibitem{Lovasz} L. Lov\'asz, \emph{On decomposition of graphs},
Studia Sci. Math. Hungar. \textbf{1} (1966), 237--238.

\bibitem{KAMAK} R. \v S\'amal, \emph{Flow-related conjecture}, Problem~15,
in \href{https://kam.mff.cuni.cz/~kamak/static/problems/2025.pdf}{\emph{KAMAK 2025, Brochure of Open Problems}}, Charles University, Prague, 2025, pp.~24--25. Attributed there to DeVos with Ghanbari and \v S\'amal.

\bibitem{SYM} A. Solganik, E. Yurov, A. Mamleev, D. Iarochkin and D. Shapko,
\emph{Isomorphic linear-forest bisections of cubic graphs with paths of order at most four},
\arxiv{2612.17977v1} (2026).

\bibitem{Tutte} W. T. Tutte, \emph{A contribution to the theory of chromatic polynomials},
Canad. J. Math. \textbf{6} (1954), 80--91. \doi{10.4153/CJM-1954-010-9}.
\end{thebibliography}
\end{document}